\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\OO}{\mathcal O}
\newcommand{\F}{\overline{\mathbb F}_2}
\newcommand{\res}[1]{\overline{#1}}
\newcommand{\mc}[1]{\pmod{#1}}
\newcommand{\eqn}[1]{\eqref{#1}}
\newcommand{\modv}{\pmod{v>1}}
\newcommand{\Q}{\mathbb Q}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,fancyhdr}
\usepackage[hidelinks,pdftitle={A Sharp Dyadic Classification of Critical Values for Symmetric Appell Sequences},pdfauthor={Sultan Zhanakhmetov}]{hyperref}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\Disc}{\operatorname{Disc}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A Sharp Dyadic Classification of Critical Values\\[4pt]
for Symmetric Appell Sequences\par}
\vspace{12pt}
{\large Sultan Zhanakhmetov\par}
\vspace{4pt}
\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\par
\vspace{5pt}24 December 2026
\end{center}
\begin{abstract}
We study two monic Appell sequences obtained from a common
reflection-invariant moment functional with dyadically integral invariant
moments. We ask when every polynomial of degree at least two has simple
critical points and the only coincidences of critical values are those
forced by reflection in even degree. For each sign we classify exactly
the residue classes of the second and fourth kernel coefficients modulo
32 and 64 that guarantee this property uniformly over all higher moments.
Of 32 classes, 28 work for the sum branch, 16 for the difference branch
and 15 for both. A normalized congruence gives a finite test with no
bound on the dyadic valuation of the index. Twenty rational certificates
prove sharpness. In every class, rational moment
sequences that are good in both branches in every degree form a dense
subset for the product dyadic topology. Applications
include consecutive and alternating power sums, geometric monodromy,
difference curves and Diophantine equations. The proof includes finite
computations with reproducible exact certificates.
\end{abstract}
\noindent\textit{2020 Mathematics Subject Classification.} Primary 11B83, 11S05.
Secondary 11B68, 11D41, 12D10.\\
\textit{Keywords.} Appell polynomials, critical values, dyadic congruences,
Newton polygons, Morse polynomials, monodromy.

\section{Introduction and classification}
An Appell sequence satisfies $P_n'=nP_{n-1}$ \cite{App}.
For a monic sequence with the reflection law $P_n(1-X)=(-1)^nP_n(X)$,
this identity locates the critical points but does not determine which
of them have the same value. A polynomial of degree $d\ge2$ is
\emph{Morse} if it has $d-1$ simple critical points with pairwise
distinct values. In even degree at least four, reflection prevents
this property. The sharp substitute allows only the pairs
$\{\alpha,1-\alpha\}$. This distinction is important in the criteria
of Kreso and Tichy \cite{KT} for equations in separated variables.

Reflection and polynomial representations in a quadratic variable
have been studied for Appell sequences by Kellner \cite{Kellner}.
For the individual Bernoulli and Euler families, the literature on
multiple roots and shifted polynomials includes Brillhart \cite{Br}
and Gy\H{o}ry and Pint\'er \cite{GP}. The author's preprints
\cite{Odd,Even,Euler} treat critical values in those families.
We develop their dyadic arguments here for arbitrary admissible moments.
The local comparisons in Sections 5--13 adapt the odd Bernoulli and
even Euler arguments. Sections 2--4 give a joint calculation in which
the kernel coefficients vary. The earlier critical-value theorems are
not used as hypotheses in the classification.

\subsection{The two sequences}
Write $\mathbb Z_2$ for the dyadic integers. Let $L$ be a reflection-invariant $\mathbb Q_2$-linear functional on
$\mathbb Q_2[Y]$ with $L(1)=2$ and $L((Y(1-Y))^i)=2m_i$,
$m_i\in\mathbb Z_2$ for all $i\ge1$. Put
\[
 k_j=(-2)^jL(Y^j)/2,\quad D_j(X)=(X+1)^j+\sigma X^j,\quad
 F_r=\sum_{j=0}^r\binom rj k_jD_{r-j},\qquad \sigma=\pm1.
\]
The normalized degree $n$ polynomials are $F_n/2$ for $+$ and
$F_{n+1}/(n+1)$ for $-$. A degree $n\ge2$ polynomial is called good here
if its derivative has simple roots and two distinct critical points have equal
values exactly when $n$ is even and they sum to one.
All comparisons take place over an algebraic closure. The result applies
to rational coefficients by base change.
Write $\PP_n^+=F_n^+/2$ and $\PP_n^-=F_{n+1}^-/(n+1)$, displaying
the sign on $F$ when needed. The index $r$ of $F_r$ and the degree $n$
therefore have opposite parity in the minus branch.
Put $K(z)=\sum_{j\ge0} k_j z^j/j!$ as a formal series. Then
\[
 \sum_{n\ge0}\PP_n^+(X)\frac{z^n}{n!}
 =e^{Xz}K(z)\frac{e^z+1}{2},\qquad
 \sum_{n\ge0}\PP_n^-(X)\frac{z^n}{n!}
 =e^{Xz}K(z)\frac{e^z-1}{z}.
\]
These identities follow by multiplication, including $F_0^-=0$.
Reflection invariance means $L(f(Y))=L(f(1-Y))$.
Consequently $M(z)=e^zK(z)=L(e^{(1-2Y)z})/2$ is even. At $X=1/2+x$
the two generating functions become
\begin{equation*}
 e^{xz}M(z)\cosh(z/2),\qquad
 e^{xz}M(z)\frac{\sinh(z/2)}{z/2}.
\end{equation*}
Both sequences are monic, Appell and symmetric about $1/2$.
The integrality condition refers to the invariant moments of $L$,
and is imposed at every index.

\subsection{The universal question}
A \emph{cell} fixes only the pair $(k_2\bmod32,k_4\bmod64)$.
A sign is \emph{guaranteed} in that cell if for every admissible
functional in it, every degree $n\ge2$ in that branch is good.
We use the word good for individual polynomials as defined above.
\begin{theorem}\label{main}
A sign is guaranteed if and only if it is absent from the entry
in its cell below. A dot means that both signs are guaranteed and
$\pm$ means that neither sign is guaranteed.
Rows are $k_2\bmod32$, columns are $k_4\bmod64$.
\[
\begin{array}{c|cccc}
&8&24&40&56\\\hline
2&\pm&\cdot&\pm&-\\
6&\cdot&-&\cdot&-\\
10&-&-&\cdot&\cdot\\
14&\cdot&\cdot&\cdot&\cdot\\
18&-&\pm&-&+\\
22&-&-&-&-\\
26&\cdot&\cdot&-&-\\
30&\cdot&\cdot&\cdot&\cdot
\end{array}
\]
There are exactly 28 guaranteed cells for plus, 16 for minus and
15 for both signs together. Every displayed sign admits a rational
counterexample, possibly using a different functional for each sign.
\end{theorem}
The theorem classifies uniform guarantees. In Section~\ref{generic}
we show that every cell contains rational choices good simultaneously
for every degree and both signs. The quantifier over the kernel cannot
be dropped. We also show that the two moduli cannot individually be
halved for this table.

\paragraph{Proof outline.}
For even $r$, the first two digits recover powers of residues.
A third comparison, after exact subtraction and division by $r$,
forces two algebraic equations in characteristic two. Their resultants
leave finitely many residue fields. A uniform congruence reduces all
degrees to a finite calculation. For odd $r$ the critical points may
be ramified. We separate the roots inside one residue class by
comparing two Taylor expansions and distinguish classes using the
value, a quadratic trace, or a quadratic field invariant.
The converse in Section~\ref{converse} constructs rational functionals
by solving linear systems over the integers.
Section~\ref{compute} specifies all computational dependencies.

\subsection{Moments and the local field}
Use $K=\mathbb Q_2^{\rm nr}$, its valuation ring $\OO$, residue field
$\F$, $v(2)=1$, $v(0)=\infty$, and Teichm\"uller representatives $[b]$.
This field is henselian, with integral value group. Reduction is denoted
by a bar, also in ramified extensions.

Write $a_2=k_2/2$, $b_4=k_4/8$. The power sums
$Y^j+(1-Y)^j$ start at $2,1$ and satisfy $s_j=s_{j-1}-Y(1-Y)s_{j-2}$.
For $j>0$ their constant term in $Y(1-Y)$ is one. Write $s_j=1+\sum_{i\ge1}c_{ji}(Y(1-Y))^i$ for $j>0$,
where $c_{ji}\in\mathbb Z$. Reflection gives
\[
 L(Y^j)=L(s_j)/2=1+\sum_{i\ge1}c_{ji}m_i\in\mathbb Z_2,\qquad
 v(k_j)\ge j-1.
\]
Equality need not hold: $m_1=1$ gives $k_3=8$. Only the lower
bound is used for general indices. Computing through index five gives
\[
 \begin{gathered}
 k_0=1,\quad k_1=-1,\quad a_2=1-2m_1,\quad b_4=1-4m_1+2m_2,\\
 k_3=2-6a_2,\quad k_5=-16+40(a_2-b_4).
 \end{gathered}
\]
Equivalently $F_r=L(D_r(X-2Y))/2$. This proves
$F_r(1-X)=\sigma(-1)^rF_r(X)$ and
$[Z^j]F_r(X+Z)=\binom rj F_{r-j}(X)$.
Writing $d_j=X^j+(X+1)^j$ in characteristic two gives
\begin{equation}\label{red}
 \bar F_j=d_j\ (j>0\ {\rm even}),\qquad
 \bar F_j=X(X+1)d_{j-2}\ (j\ge3\ {\rm odd}),\qquad \bar F_1=1.
\end{equation}
Indeed only indices zero and one survive. In particular $e_j=F_j(0)$ is
a unit for $j=1$ and positive even $j$, and integral otherwise. These units concern $F_j(0)$, not $k_j$.
Conversely any two odd $a_2,b_4$ are obtained by taking
$m_1=(1-a_2)/2$ and $m_2=(1-2a_2+b_4)/2$.
Indeed a functional with the prescribed moments is obtained by averaging
each polynomial with its reflection, then applying the specified
functional on the invariant subring $\mathbb Q_2[Y(1-Y)]$.

\section{Even index and the first two digits}
Take $r\ge4$ even. The integral roots of $F_{r-1}$ have distinct residues
$0,1$ and $b$ with $c=b+1$, $bc\ne0$, $b^{r-3}=c^{r-3}$.
There are $r-2$ of them since $r-3$ is odd, by the substitution $b/c$.
Each lifts uniquely in $\OO$ by Hensel. This exhausts the minus branch.
For plus the remaining simple root is $1/2$ by reflection. Its value
has valuation $1-r$ since $F_r(1/2)=L((1/2-2Y)^r)$ by reflection,
and after extracting $2^{1-r}$ the remaining factor is a unit
(the terms $4^jL(Y^j)/2$ are even for $j>0$).
The plus index two is immediate from the degree.

For an integral critical point $\alpha$ set $A=[b], C=[c]$. Then
\[
 F_r(\alpha)\equiv C^r+\sigma A^r\pmod4.
\]
To verify this, write $\alpha=A+2h$ and $\alpha+1=C+2k$.
For either argument $V+2z$, the linear term in its $r$th power
is $2rV^{r-1}z$, divisible by four, and all subsequent terms
are divisible by four as well. This accounts for the kernel index zero.
The next two terms together are
\[
 -rD_{r-1}(\alpha)+r(r-1)a_2D_{r-2}(\alpha).
\]
When $r\equiv2\bmod4$, divide these two terms by two and reduce.
Since $a_2$ and $r-1$ are odd, the result is
\[
 d_{r-1}(b)+d_{r-2}(b)
 =b^{r-2}c+c^{r-2}b=bc\,d_{r-3}(b).
\]
This vanishes also at the endpoints, without dividing by $bc$.
Indices one and two vanish separately for $4\mid r$, and cancel for
$r\equiv2\bmod4$ since $d_{r-1}+d_{r-2}=bc\,d_{r-3}=0$ at $b$.
Higher terms vanish. Squaring $[\sqrt x]+[\sqrt y]$ gives
$[x]+[y]\equiv[x+y]+2[\sqrt{xy}]\pmod4$.
Indeed the square of the sum on the left before expansion is
congruent to $[x+y]$ modulo four, and the two signs of twice a
representative agree modulo four. Thus if the two digits of the sum
are $s_0,s_1$ (meaning $[s_0]+2[s_1]$), its entries are the roots
of $Z^2+s_0Z+s_1^2$. For the difference, use $-[y]=[y]-2[y]$.
The digits are $s_0=x+y$ and $s_1=\sqrt{xy}+y$.
If $s_0\ne0$, we obtain $y=s_1^2/s_0$ and then $x=s_0+y$.
Thus a sum recovers the unordered pair, and a difference recovers
the ordered pair if $x+y\ne0$, since $(\sqrt{xy}+y)^2=y(x+y)$.
This separates the endpoint residues from all others and from one
another except for allowed reflection in plus.

Put $t=bc$, $u=b^{r-3}=c^{r-3}$ and $U=[u]$ off the endpoints.
The sum of the recovered entries is $u(1+t)$ and the product $u^2t^3$.
For minus, if the residue sum is zero the ordered pair need not
be recoverable. In this case $u(1+t)=0$ forces $t=1$ for both points.
If $t=1$, both residues are in the same reflection pair. For minus
a collision requires value zero, treated below. For $t\ne1$ reflect
the second point in plus if necessary. With primes for its data we have
\begin{equation}\label{pair}
 b^r=b'^r,\quad c^r=c'^r,\qquad
 t^3/(1+t)^2=t'^3/(1+t')^2.
\end{equation}
If $t=t'$ the ordered entries separate the two possibilities. Hence
assume $t\ne t'$.

\section{The additional invariant}
Put $\iota =(1+\sigma)/2$, $\lambda=(a_2+1)/2\bmod2$,
$\epsilon=(r/2-1)\bmod2$. Write $\alpha=A+2h,\ \alpha+1=C+2k$,
$\rho=\bar h,\ q=\bar k$. All calculations in this section concern off-endpoint residues.
We first compute the binary digit of the critical lift. The identity
$A+1\equiv C+2[\sqrt b]\pmod4$ and the equality
$A+2h+1=C+2k$ give $q=\rho+\sqrt b$. In particular $k$ and $h$
cannot in general be identified modulo two.

Since $C^{r-3}=A^{r-3}=U$ exactly, the zeroth and first kernel
terms of the critical equation, divided by $U$, are given by
\[
\begin{aligned}
 D_{r-1}(\alpha)/U
 &\equiv C^2+\sigma A^2+2(Ck+\sigma Ah),\\
 -(r-1)D_{r-2}(\alpha)/U
 &\equiv -(r-1)(C+\sigma A)\pmod4.
\end{aligned}
\]
The factor $r-1$ multiplying the increments in the first line
reduces to one modulo two. In the second line the exponent $r-2$
is even. The index two term is a multiple of $2D_{r-3}(\alpha)$,
which vanishes modulo four. The bound $v(k_j)\ge j-1$ handles
$j\ge3$.
From $F_{r-1}(\alpha)/U$ modulo four we obtain
\[
 0\equiv C^2-A^2-(r-1)(C-A)+2(Ck-Ah)+2\iota (A^2-A)\pmod4.
\]
Indeed the index two term has zero residue factor $d_{r-3}$ and
higher terms vanish. The change from minus to plus in the first
two terms is $2(A^2-(r-1)A)\equiv2(A^2-A)\pmod4$.
Factor the terms without increments for the minus sign as
$(C-A)(C+A-(r-1))$. We have $\overline{C-A}=1$ and
$A+C\equiv1+2[\sqrt t]\pmod4$. In particular
\[
 \overline{\frac{C+A-(r-1)}2}
 =\sqrt t+\overline{1-r/2}=\sqrt t+\epsilon.
\]
The other two contributions after division by two have residues
$cq+b\rho=\rho+c\sqrt b$ and $\iota(b^2+b)=\iota t$.
Reducing the entire equation now gives
$0=\sqrt t+\epsilon+\rho+c\sqrt b+\iota t$, hence
\[
 \rho=\sqrt t+\epsilon+c\sqrt b+\iota t.
\]
\paragraph{Normalized critical value.}
Subtract $C^r+\sigma A^r$ from $F_r(\alpha)$ and divide by $rU$.
For $V=A,C$ with corresponding increment $z=h,k$,
\[
 \frac{(V+2z)^r-V^r}{rU}
 =\sum_{j=1}^r\frac{2^j}{j}\binom{r-1}{j-1}V^{3-j}z^j
 \equiv 2V^2z+2(r-1)Vz^2\pmod4 .
\]
Negative exponents here are harmless since $V$ is a unit.
For the positive kernel indices the coefficient after extracting
$1/U$ is $(k_j/j)\binom{r-1}{j-1}$. At indices one and two
it is $-1$ and $a_2(r-1)$, respectively. At index three,
$k_3=2-6a_2$ is divisible by four. At index four it is
$2b_4\binom{r-1}3$, and the remaining power sum has residue
\[
 \overline{D_{r-4}(\alpha)/U}=c^{-1}+b^{-1}=1/t.
\]
In this off-endpoint case $r\ge6$. At every index $j\ge5$
the bound $j-1-v(j)\ge4$ suffices. In the following display
the signs in terms already multiplied by two may be interchanged
modulo four.
Modulo four the respective contributions of indices $0,1,2,4$ are
\[
\begin{aligned}
 &2(C^2k-A^2h)+2(r-1)(Ck^2-Ah^2),\\
 &-C^2-\sigma A^2-2(Ck-Ah),\\
 &a_2(r-1)(C+\sigma A),\\
 &2\epsilon[1/t].
\end{aligned}
\]
For index zero the coefficient of increment order $j$ has valuation
at least $j-v(j)$ after division. For positive kernel indices the bound
is $j-1-v(j)$, using $\binom rj/r=\binom{r-1}{j-1}/j$.
Index four uses $\binom{r-1}3\equiv\epsilon\bmod2$.
The constant part of lines two and three, divided by two, reduces to
$r/2+\sqrt t+\lambda+\iota t$ by factoring $C-A$ for the minus sign.
In detail, the minus constant is
$(C-A)(a_2(r-1)-C-A)$. Here
$(a_2(r-1)-1)/2\equiv r/2-\lambda\pmod2$.
The plus correction divided by two is $-A^2+a_2(r-1)A$, of residue $t$.
The increments divided by two reduce to
$(c^2+c)q+(b^2+b)\rho+cq^2+b\rho^2$.
Using $q=\rho+\sqrt b$ and $\sqrt t=b+\sqrt b$, we can simplify the increments in two steps.
First $c^2+c=b^2+b=t$ and $q+\rho=\sqrt b$, while
$cq^2+b\rho^2=\rho^2+cb=\rho^2+t$.
Second, squaring the lift formula gives
$\rho^2=t+\epsilon+c^2b+\iota t^2$.
As $c^2b=ct$ and $c+\sqrt b=1+\sqrt t$, this gives
$t\sqrt b+\rho^2+t=t(1+\sqrt t)+\epsilon+\iota t^2$.
Consequently
\[
 \overline{\frac{F_r(\alpha)-C^r-\sigma A^r}{2r}}
 =u\left((1+t)(1+\sqrt t+\iota t)+\lambda+\epsilon/t\right).
\]
Here $r/2+\epsilon=1$ in the residue field.
The subtracted lifts agree exactly by \eqref{pair}. Divide by $u(1+t)$.
Thus $\sqrt t+\iota t+\lambda/(1+t)+\epsilon/(t(1+t))$
is unchanged under priming. Put $s=t+t'\ne0$, $p=tt'$.
After clearing denominators in \eqref{pair}, the two sides sum to
\[
 t^3(1+t')^2+t'^3(1+t)^2=s(s^2+p+p^2).
\]
Thus $p^2+p=s^2$. For the other invariant the sums of the
reciprocal terms are $s/(1+s+p)$ and
$s(1+s)/(p(1+s+p))$, respectively. Here
$1+s+p=(1+t)(1+t')\ne0$ and $p\ne0$.
The other equation gives
$\sqrt s+\iota s=s(\lambda p+\epsilon(s+1))/(p(1+s+p))$.
Squaring, using $(1+s+p)^2=1+p$ and dividing by $s^2$ gives
\begin{equation}\label{elim}
 p^2+p+s^2=0,\qquad (\iota s^2+s)p+\epsilon(s+1)^2+\lambda p^2=0.
\end{equation}
\section{Uniform finite reduction}
\begin{lemma}
Fix the sign, and restrict to even $r\ge4$ as above.
For a fixed off-endpoint residue $b$ in $\mathbb F_Q$, $Q=2^d$,
with $A=[b]$, $C=[b+1]$, the normalized quantity
\[
 R_r(y)=\frac{F_r(y)-C^r-\sigma A^r}{r}\pmod {16}
\]
at any fixed lift $y$ in the unramified degree $d$ field depends only on
$r\bmod 16(Q-1)$, $a_2\bmod16$ and $b_4\bmod8$.
The same holds at the unique critical lift if the residue is critical.
\end{lemma}
\begin{proof}
For each of $y,y+1$ write the unit as $V+2h$ with $V$ its Teichm\"uller
lift. Then
\[
 \frac{(V+2h)^r-V^r}{r}=
 \sum_{j\ge1}\frac{2^j}{j}\binom{r-1}{j-1}V^{r-j}h^j.
\]
Only $j=1,2,3,4$ can contribute since $j-v(j)\ge4$ thereafter.
For the other terms use exactly
\[
 \begin{aligned} R_r(y)&-\frac{D_r(y)-C^r-\sigma A^r}{r}
 \\ &\equiv -D_{r-1}(y)+a_2(r-1)D_{r-2}(y)
 \\ &\quad +\frac{2-6a_2}{3}\binom{r-1}2D_{r-3}(y)
 +2b_4\binom{r-1}3D_{r-4}(y)\pmod {16}.\end{aligned}
\]
Indeed $j-1-v(j)\ge4$ for $j\ge5$, including $j=8$.
Changing $r$ by a multiple of $16(Q-1)$ changes
$\binom{r-1}{l}$ for $l=0,1,2,3$ by multiples of $16,16,8,8$
respectively, by Vandermonde's identity. In both displays the last two
coefficients absorb the lost digit. Explicitly, for $D>0$ divisible
by $16(Q-1)$ we have $v(\binom D i)\ge4-v(i)$ for $1\le i\le3$.
In the unit expansion the valuations of $2^j/j$ for $j=1,2,3,4$
are $1,1,3,2$. In the kernel expansion those of $k_j/j$ are at least
$0,0,2,1$. Thus the precision after multiplication is always sufficient.
Changing $a_2$ by $16$ or $b_4$ by $8$ preserves every displayed
kernel coefficient modulo 16. Powers of the units are periodic
modulo 16 since their $(Q-1)$st powers lie in $1+2\OO$, and four
squarings suffice. These arguments take the quotient before truncation.

For $F_{r-1}(y)$ modulo eight only indices through three matter.
The same binomial bounds and unit periodicity apply. Hence its unique
simple-root lift is unchanged modulo eight.
Indeed for two lifts in this class, the divided difference of
$F_{r-1}$ reduces to its nonzero derivative. Evaluate one critical
polynomial at the root of the other. Its value is divisible by eight,
so the two lifts agree modulo eight. If $v(y-\alpha)\ge3$
at a critical lift $\alpha$, the degree $j\ge2$ Taylor term after
division by $r$ has valuation at least $3j-v(j)\ge5$.
The linear term vanishes. This proves the assertion at the moving lift. In a comparison of two critical
points it is essential to cancel the Teichm\"uller terms before comparing
quotients. The raw test for one representative $r_0$ uses modulus
$2^{4+v(r_0)}$. For another $r$ in its progression it is the
\emph{normalized} test that agrees, even if $v(r)\ne v(r_0)$.
\end{proof}

\subsection{Exhaustion of residues}
Substitute $p=t^2+st$ into \eqref{elim} and take the resultant in $s$.
After removing factors $t,t+1$ and repeated factors the following
are the possible factors. Write $f_2=t^2+t+1$, $f_3=t^3+t^2+1$,
$f_4=t^4+t+1$, $f_6=t^6+t+1$, $f_{10}=t^{10}+t^7+t^6+t^2+1$.
\[
\begin{array}{cc|cc}
 \iota &\lambda&\epsilon=0&\epsilon=1\\\hline
 0&0&1&f_6\\
 0&1&1&f_3\\
 1&0&f_4&f_2 f_4\\
 1&1&f_3&f_{10}
\end{array}
\]
Both $t,t'$ satisfy the indicated condition by symmetry. A constant
entry excludes the case. The attached scripts verify these polynomial
operations over $\mathbb F_2$. For $\iota =1,\lambda=0$, every possible
$b$ lies in $\mathbb F_{16}$, since $b^2+b=t$ and the roots of
$f_2,f_4$ have absolute trace zero there. Equivalently the additional
script counts all twelve solutions. For all fifteen exponents modulo
15 no two nonreflected such residues pass the critical and power tests,
even allowing both factors together.

For each remaining factor the script verifies irreducibility, finds
twice its degree many $b$ in the indicated field, and checks that
simultaneous reflection and Frobenius suffice to fix the first residue.
Frobenius lifts over $\mathbb Q_2$ and reflection preserves equality.
Using bit masks for coefficients in increasing powers of the generator,
the field modulus, first residue, possible partner and exponent modulo
$Q-1$ are as follows.
\[
\begin{array}{ccc|rrrr}
 \iota &\lambda&\epsilon&{\rm modulus}&b& b'&r\\\hline
 0&0&1&67&38&48&45\\
 0&1&1&67&34&44,53&21\\
 1&1&0&67&34&44,53&21\\
 1&1&1&1221&314&149&561
\end{array}
\]
The tests are $(b/c)^{r-3}=(b'/c')^{r-3}=1$ and the first two
equalities of \eqref{pair}. Enumeration may keep extraneous pairs,
which can only weaken sufficiency. For $t=1$ in minus we instead
take modulus 7 and $b=2$ in mask notation. Criticality forces $3\mid r$
and the Teichm\"uller difference is zero. The eight multiples
$6,12,\ldots,48$ suffice for the zero-value test.

\subsection{Interpreting the computation}
For each row enumerate $r=r_0+j(Q-1)$, $0\le j<16$, retaining
$r\equiv2(1-\epsilon)\bmod4$. For every admissible representative
$a_2,b_4$ use the lift modulo eight. Starting with the mask, at steps
$i=1,2$ add $2^i$ times the residue of $F_{r-1}(y)/2^i$ divided by
$\bar F_{r-2}(b)$. This is Hensel correction since $r-1$ is odd.
The quotient ring uses the binary modulus lifted coefficientwise to
integers. Its reduction is a field, so it computes in an unramified
extension. The script works modulo $2^{4+v(r)}$ at each representative.
The powers subtracted in $R_r$ cancel exactly between the two points,
or within the single point for the zero test. Thus a nonzero raw
difference at that precision excludes equality for every lift of the
parameters and exponent. Truncating the script at kernel index ten is
more than sufficient by the lemma. Its choice $m_i=0$ for $i\ge3$
does not affect this test.

The surviving pairs in coordinates $(a_2,b_4)$ are
\[
\begin{array}{c|l}
+ &(1,1),(1,5),(9,3),(9,7)\\
-\ {\rm distinct}\ t &(3,3),(11,7),(5,1),(9,3),(13,5),(1,7)\\
-\ {\rm zero}&(3,3),(3,7),(11,1),(11,5),(11,3),(11,7),\\
 & (1,5),(5,3),(9,1),(13,7),(1,1),(9,5).
\end{array}
\]
Taking unions and converting to $(2a_2,8b_4)$ gives the marked entries
of the table. At this stage we have only an inclusion. Any failure
at even index lies among these entries for the corresponding sign.
A surviving congruence alone does not imply a collision in
characteristic zero. Section~\ref{converse} proves the reverse inclusion
by exact witnesses, after the odd-index analysis in Sections 5--13.
No extra-digit experiment is used as an exclusion. In particular,
for an unmarked minus branch $F_N$ with even $N$ has only simple
zeros: a multiple zero would be a critical zero and so would its
reflection. If distinct, the two points would violate the odd-degree conclusion, since
the degree in this branch is $N-1$. The midpoint is not critical, since all critical points
are integral. For $N=2$ this follows from $F_2=2X-1$ in minus.

\section{Odd index and binomial valuations}
From now on $r=N+1$, $N=2^aw=Mw$ with $w$ odd,
$a=v(N)\ge1$ (so $a$ is the valuation exponent, distinct from the kernel parameter $a_2$).
Write $H=F_N$, $G=F_{N+1}$. Thus $G'=(N+1)H$.
The following parts adapt the two odd-index local arguments to the
present kernels, with separate treatments of the two signs.
For either sign,
\begin{equation}\label{trans}
 [Z^j]F_m(y+Z)=\binom mj F_{m-j}(y).
\end{equation}
For $1\le j\le M$ and $2\le j\le M$, respectively,
\begin{equation}\label{bin}
 v\binom Nj=a-v(j),
\end{equation}
\begin{equation}\label{binplus}
 v\binom{N+1}j=a-v(j(j-1)).
\end{equation}
Extract $N/j$ and $N(N+1)/(j(j-1))$ respectively.
The remaining binomial coefficients from row $N-1$ are odd because
its low $a$ binary digits are ones.

\section{The plus branch and its root classes}
Here write $T_j=D_j$. Since $k_2\equiv2/3\bmod4$ and
$k_j\equiv0\bmod4$ for $j\ge3$,
\begin{equation}\label{dup}
 F_m\equiv T_m-mT_{m-1}+\tfrac23\binom m2 T_{m-2}\pmod4
 \qquad(m\ge2).
\end{equation}
\subsection{The partition of the roots}
Equation \eqn{red} gives
\[
 \res H(X)=\bigl(X^w+(X+1)^w\bigr)^M.
\]
The polynomial inside parentheses has degree $w-1$, since $w$ is odd. Its roots are precisely the distinct elements $b=1/(\eta-1)$ with $\eta^w=1$, $\eta\ne1$ in $\F$. None is $0$ or $1$. For each such $b$ fix
\begin{equation}\label{lift}
 x=\frac1{\xi-1},\qquad \xi=[\eta],\qquad
 U=x^N=(x+1)^N,\qquad t=b(b+1).
\end{equation}
In particular, $x,x+1,U$ are units in $\OO$. Since $x/[b]\in1+2\OO$ and $N$ is even,
\begin{equation}\label{unit}
 U\equiv[b^N]\pmod4.
\end{equation}

The last unit coefficient of $H$ is at index $N-M$, and its leading coefficient is $2$. The segment from $(N-M,0)$ to $(N,1)$ is a Newton edge since all intermediate coefficients have valuation at least one. It accounts for exactly $M$ roots of valuation $-1/M$. For any finite extension $L/K$, the value group is $(1/e)\mathbb Z$ with $e$ the ramification index, which divides $[L:K]$. In particular, adjoining a root of valuation $-1/M$ gives a degree divisible by $M$. Hence they form a single irreducible factor of degree $M$ and are simple in characteristic zero.

For each $b$ in \eqn{lift}, the first unit coefficient of $H(x+Z)$ is at index $M$. The descending part of its Newton polygon therefore accounts for exactly $M$ roots of positive valuation, counted with multiplicity. If the constant coefficient vanishes, zeros at the origin are included in this count. More explicitly, if $Z^r$ is the exact power of $Z$ dividing $H(x+Z)$, the lower polygon starts at index $r$. All coefficients before $M$ have positive valuation when nonzero, and all coefficients after $M$ have nonnegative valuation. The negative slopes therefore have total horizontal length $M-r$, and the root $Z=0$ contributes $r$ more. Thus the total is $M+(w-1)M=N$. If $w=1$ only the nonintegral part occurs.

The monic product of $Z-u$ over the $M$ roots $u$ of positive valuation belongs to $\OO[Z]$. Indeed, the class is invariant under the absolute Galois group of $K$ by uniqueness of the extended valuation, and all elementary symmetric functions are integral. Division by this monic polynomial leaves a quotient in $\OO[Z]$ with unit constant coefficient, since the monic factor reduces to $Z^M$ and the coefficient at $M$ is a unit.

\section{Integral classes and simplicity}\label{classes}
We establish the local factorizations before comparing values. This also gives a direct proof of the simplicity needed in the argument.

\subsection{The case \texorpdfstring{$4\mid N$}{4 divides N}}
Both $N$ and $\binom N2$ are even, with $4\mid N$. Hence \eqn{dup} gives $H(x)\equiv2U\pmod4$. The Newton polygon of $H(x+Z)$ has an edge from $(0,1)$ to $(M,0)$ because every coefficient of index less than $M$ is divisible by two. Thus the $M$ roots $x+u$ in this class satisfy $v(u)=1/M$. As before the denominator forces a single irreducible factor of degree $M$ over $K$, which is separable.

\subsection{The quadratic classes}\label{quadratic}
Suppose $M=2$ and there is an integral class. Then $N\ge6$. Write
\[
 H(x+Z)=\sum H_jZ^j,\qquad G(x+Z)=\sum G_jZ^j.
\]
The local factorization has the form
\[
 H(x+Z)=(Z^2-SZ+P)V(Z),\qquad
 V(Z)=\sum V_jZ^j\in\OO[Z],
\]
where $V_0$ is a unit and $S,P\in2\OO$. Thus $S=u_1+u_2$ and $P=u_1u_2$ for the two roots $x+u_1,x+u_2$ in the class.

\begin{lemma}\label{SP}
In the notation of \eqn{lift}, the two coefficients satisfy
\begin{equation}\label{sp}
 \res{S/2}=t+1,\qquad \res{P/2}=t^2+t+1.
\end{equation}
\end{lemma}
\begin{proof}
We first compute
\begin{equation}\label{h012}
 \res{\frac{H_0}{2U}}=1+\frac1t+\frac1{t^2},\qquad
 \res{\frac{H_1}{2U}}=\frac{t+1}{t^2},\qquad
 \res{\frac{H_2}{U}}=\frac1{t^2}.
\end{equation}
For the first identity use \eqn{dup}, $T_N(x)=2U$, and
\[
 \res{T_{N-1}(x)/U}=\frac1b+\frac1{b+1}=\frac1t,
 \qquad \res{T_{N-2}(x)/U}=\frac1{t^2}.
\]
Here both $N/2$ and $\binom N2$ are odd. For the second identity use $H_1=N\cdot F_{N-1}(x)$ and the odd case of \eqn{red}, which gives
\[
 \res{F_{N-1}(x)/U}
 =\frac1b+\frac{b}{(b+1)^2}+\frac1{b^2}
 =\frac{t+1}{t^2}.
\]
The even case of \eqn{red} and \eqn{trans} give the third identity.

The reduction of $H(x+Z)$ is a square. Dividing this reduction by $Z^2$ leaves a square, so $V_1$ is even. Comparing coefficients gives
\[
 H_0=PV_0,\qquad H_1=-SV_0+PV_1,\qquad H_2=V_0-SV_1+PV_2.
\]
Thus $H_2\equiv V_0\pmod2$, and
\begin{equation}\label{HP}
 H_0\equiv PH_2\pmod4,\qquad H_1\equiv-SH_2\pmod4.
\end{equation}
Dividing each congruence by two and using \eqn{h012} proves \eqn{sp}.
\end{proof}

If $t^2+t+1\ne0$, then $v(P)=1$. The quadratic is Eisenstein over $K$. We call this a \emph{ramified class}. If $t^2+t+1=0$, then $v(P)\ge2$ and $v(S)=1$, because $t+1\ne0$. The polynomial
\[
 Y^2-(S/2)Y+P/4
\]
has two distinct roots modulo two in $\F$. By Hensel's lemma they lift to distinct roots in $\OO$. Thus both $u_i$ belong to $2\OO$. We call this a \emph{split class}. This proves simplicity in every case.

\section{Nonintegral critical points}
For $m\ge0$ let
\[
 \mathcal{R}_m(Y)=Y^mF_m(1/Y)=\sum_{j=0}^m\binom mj e_jY^j.
\]
Here $\mathcal{R}_0=2$. These reciprocal polynomials will be used only in this section.

\begin{lemma}\label{recip}
If $v(y)=1/M$, then for every $m\ge0$,
\[
\begin{aligned}
 v(\mathcal{R}_m(y))&=2^{v_2(m)}/M &&\text{if }m>0\text{ and }M\nmid m,\\
 v(\mathcal{R}_m(y))&\ge1 &&\text{if }M\mid m,\\
 v(\mathcal{R}_m(y))&=1 &&\text{if }2M\mid m.
\end{aligned}
\]
In particular $v(\mathcal{R}_m(y))=1/M$ for odd $m$, and $v(\mathcal{R}_m(y))\ge1/M$ for every $m$.
\end{lemma}
\begin{proof}
For $m>0$ the least positive $j$ with $\binom mj$ odd is $r=2^{v_2(m)}$. At this index $e_r$ is a unit, including $r=1$. If $r<M$, the term of index $r$ has valuation $r/M<1$. Every earlier term has valuation at least one and every later term has valuation at least $(r+1)/M$. If $M\mid m$, all terms of index $1\le j<M$ have valuation greater than one and terms with $j\ge M$ have valuation at least one. If $2M\mid m$, the term at $M$ also has valuation greater than one, so the constant term $2$ is uniquely minimal. This includes the constant polynomial $\mathcal{R}_0$.
\end{proof}

For a nonintegral root $\alpha$ we have
\[
 v(G(\alpha))=(N+1)v(\alpha)+v(\mathcal{R}_{N+1}(1/\alpha))=-w.
\]
Every integral critical point has integral value under $G$. It remains in this section to distinguish two nonintegral points.

\begin{lemma}\label{dist}
For distinct nonintegral roots $\alpha,\beta$ of $H$, set $u=(\beta-\alpha)/\alpha$. Then
\begin{equation}\label{ed}
 e=v(u)=2^{-i}-M^{-1}\qquad\text{for some }0\le i<a.
\end{equation}
\end{lemma}
\begin{proof}
First we show $e>0$. For $y=1/\alpha$ or $1/\beta$, we have $\mathcal{R}_N(y)=0$. The constant term and the term at $M$ both have valuation one, since $\binom NM$ is odd and $e_M\equiv1\pmod2$ by the reduction at zero. Every other term has larger valuation. After division by two the reduced equation is $1+\res{y^M/2}=0$, so $\res{y^M/2}=1$. Taking the ratio for the two choices of $y$ gives $\res{(\beta/\alpha)}^M=1$. The only $M$th root of unity in characteristic two is $1$, proving the claim.

Now write
\[
 \alpha^{-N}H(\alpha(1+Z))=\sum_{j=1}^N h_jZ^j,
 \qquad h_j=\binom Nj\mathcal{R}_{N-j}(1/\alpha).
\]
For $1\le j<M$ put $s=v_2(j)$. Since $v_2(N-j)=s$, \eqn{bin} and Lemma~\ref{recip} give $v(h_j)=a-s+2^s/M$. At $j=M$, we have $2M\mid N-M$ and $\binom NM$ is odd. Consequently
\begin{equation}\label{hpowers}
 v(h_{2^s})=a-s+\frac{2^s}{M}\qquad(0\le s\le a).
\end{equation}
For $j>M$ we only need $v(h_j)\ge1$. If $M\nmid j$, the binomial coefficient is even. Otherwise $M\mid N-j$ and the inequality in Lemma~\ref{recip} applies. No divisibility of $N-j$ by $2M$ is needed in this last case.

At positive $e$, each nondyadic index $j<M$ gives a strictly larger term valuation than $2^{v_2(j)}$, and each $j>M$ gives a strictly larger valuation than $M$. At the powers of two the successive differences of the term valuations are
\[
 -1+2^s(e+1/M)\qquad(0\le s<a).
\]
They increase strictly with $s$. Since the sum vanishes at $u$, its minimum must be attained at least twice, so one of these differences is zero. This gives \eqn{ed}.
\end{proof}

\begin{proposition}\label{nonint}
Distinct nonintegral roots of $H$ have different values under $G$.
\end{proposition}
\begin{proof}
Keep the notation of Lemma~\ref{dist}. The linear term vanishes because $G'(\alpha)=0$. Write
\[
 \alpha^{-N-1}\bigl(G(\alpha(1+Z))-G(\alpha)\bigr)
 =\sum_{j=2}^{N+1}g_jZ^j,\qquad
 g_j=\binom{N+1}j\mathcal{R}_{N+1-j}(1/\alpha).
\]
For even $j\le M$ the reciprocal polynomial has odd index. Hence the valuations at $Z=u$ for $j=2^s$ are
\[
 V_s=a-s+1/M+2^se,\qquad 1\le s\le a.
\]
For $1\le s<a$ the difference $V_{s+1}-V_s=-1+2^se$ is never zero. Indeed, if $i<a-1$ in \eqn{ed}, then $2^{-i-1}<e<2^{-i}$. If $i=a-1$, then $e=2^{-a}$ and every displayed difference is negative. The differences increase strictly, so the minimum is unique. When $a=1$ there is just one index.

For even $j\le M$ which is not a power of two, \eqn{binplus} and Lemma~\ref{recip} give $v(g_j)=a-s+1/M$ with $s=v_2(j)$. Since $j>2^s$, we have $v(g_ju^j)>V_s$. For odd $3\le j\le M$ use $s=v_2(j-1)$. This time $v(g_j)\ge a-s+1/M$, and again $j>2^s$. For every $j>M$,
\[
 v(g_ju^j)\ge 1/M+je>1/M+Me=V_a.
\]
The unique minimal term cannot cancel, proving the proposition.
\end{proof}

\section{Two points in one integral residue class}
For a center $y$ reducing to $b$, write
\[
 H(y+Z)=\sum h_jZ^j,\qquad G(y+Z)=\sum g_jZ^j.
\]
Here $b$ is one of the integral classes in \eqn{lift}. In particular $w>1$, so $N>M$. We first compare coefficients at the same index, then use the exact derivative relation
\begin{equation}\label{der}
 jg_j=(N+1)h_{j-1}\qquad(1\le j\le N+1).
\end{equation}

\begin{lemma}\label{ratio}
For $j=2^s$ with $1\le s\le a$, we have
\begin{equation}\label{ratioeq}
 v(h_j)=a-s,\qquad
 \res{g_j/h_j}=A_j,\qquad A_j=b+(b+1)^j.
\end{equation}
\end{lemma}
\begin{proof}
We calculate in $\F$ using $b^N=(b+1)^N$. The even case of \eqn{red} gives
\[
 \res{F_{N-j}(y)}
 =\frac{b^N}{t^j}\bigl((b+1)^j+b^j\bigr)=\frac{b^N}{t^j}.
\]
The last equality uses that $j$ is a power of two. This proves the valuation claim by \eqn{bin}. The odd case gives
\begin{align*}
 \res{F_{N+1-j}(y)}
 &= b^{N+1-j}+b(b+1)^{N-j}+b^{N-j}\\
 &=\frac{b^N}{t^j}\bigl((b+1)^{j+1}+b^{j+1}\bigr)
 =\frac{b^N}{t^j}A_j.
\end{align*}
Finally $\binom{N+1}j/\binom Nj=(N+1)/(N+1-j)$ is a unit of residue one. Taking this ratio before reduction proves \eqn{ratioeq}, even when both coefficients reduce to zero.
\end{proof}

\begin{proposition}\label{same}
If $\alpha\ne\beta$ are roots of $H$ with the same integral residue $b$, then $G(\alpha)\ne G(\beta)$.
\end{proposition}
\begin{proof}
Take $y=\alpha$ and let $z=\beta-\alpha$, $d=v(z)>0$. We have $h_0=g_1=0$. Put $\delta=v(F_{N-1}(\alpha))$. This is finite by simplicity of $\alpha$ and is nonnegative by integrality. Then $v(h_1)=a+\delta$. The argument below allows every $\delta\ge0$.

\paragraph{Possible distances.}
For $2\le j<M$ the lower bound $v(h_j)\ge a-v_2(j)$ follows from \eqn{bin}. At a power of two it is an equality by Lemma~\ref{ratio}. For odd $j\ge3$ in this range, $a+jd>a-1+2d$, so index $2$ dominates it. For an even index which is not a power of two, the term at $2^{v_2(j)}$ has smaller valuation. Every $j>M$ gives valuation at least $jd>Md$. Thus the possible minimum in $H(\alpha+z)$ is among
\[
 a+\delta+d,\qquad a-s+2^sd\quad(1\le s\le a).
\]
The consecutive differences are $d-1-\delta$ and then $-1+2^sd$ for $1\le s<a$. They are strictly increasing. A repeated minimum is necessary, so
\begin{equation}\label{din}
 d=1+\delta\quad\text{or}\quad d=2^{-i}\quad(1\le i<a).
\end{equation}

\paragraph{The first distance.}
If $d=1+\delta$, then \eqn{der} gives $v(g_2z^2)=a-1+\delta+2d$. For $3\le j\le M$, \eqn{binplus} gives
\begin{align*}
 v(g_jz^j)-v(g_2z^2)
 &\ge (j-2)d+1-\delta-v_2(j(j-1))\\
 &=j-1-v_2(j(j-1))+(j-3)\delta>0.
\end{align*}
Indeed only one of $j,j-1$ is even, so $2^{v_2(j(j-1))}\le j<2^{j-1}$ for $j\ge3$. For $j>M$, the bound $v(g_jz^j)\ge jd$ suffices because
\[
 (M-1)d-(a-1+\delta)=M-a+(M-2)\delta>0.
\]
This includes $M=2$. The quadratic term is uniquely minimal, so the difference of values is nonzero.

\paragraph{The other distances.}
Suppose $d=1/k$ with $k=2^i$, $1\le i<a$. Exactly the terms of indices $k,2k$ in $H(\alpha+z)$ have the minimal valuation $L=a-i+1$. Dividing by $h_kz^k$ and reducing yields
\[
 \res{\frac{h_{2k}z^{2k}}{h_kz^k}}=-1.
\]
For $G(\alpha+z)-G(\alpha)$ the lower bounds at the powers of two are $a-s+2^sd$, with minimum $L$ at $k,2k$. Every nondyadic index $2\le j\le M$ gives a strictly larger valuation. In fact, for even $j$ put $s=v_2(j)$ and for odd $j$ put $s=v_2(j-1)$. In both cases \eqn{binplus} gives $v(g_j)\ge a-s$ and $j>2^s$. For $j>M$ we have $jd>M/k=2^{a-i}\ge a-i+1$.
Consequently Lemma~\ref{ratio} gives
\begin{align*}
 \res{\frac{G(\alpha+z)-G(\alpha)}{h_kz^k}}
 &= A_k-A_{2k}\\
 &= (b+1)^k+(b+1)^{2k}
 =\bigl(b(b+1)\bigr)^k=t^k\ne0 .
\end{align*}
This argument permits either one of the two coefficients of $G$ to have valuation above its lower bound. It proves the exact equality $v(G(\beta)-G(\alpha))=L$ and completes the proof.
\end{proof}

\section{Different integral residue classes}
We use the fixed center $x$ of \eqn{lift} and again write $H_j,G_j$ for the Taylor coefficients at $x$. For every root $\alpha$ reducing to $b$, \eqn{red} gives
\begin{equation}\label{value0}
 \res{G(\alpha)}=b^{N+1}+b(b+1)^N+b^N=b^N.
\end{equation}
We will recover $b$ itself. Recall that $U=x^N$ can be replaced by $[b^N]$ modulo four by \eqn{unit}.

\subsection{Recovery from a single value when \texorpdfstring{$4\mid N$}{4 divides N}}
Let $\alpha=x+u$ with $v(u)=1/M$. Formula \eqn{dup} gives
\[
 H_0\equiv2U\pmod4,\qquad G_0\equiv U(2x-1)\pmod4.
\]
Indeed $T_{N+1}(x)=U(2x+1)$, $T_N(x)=2U$, and $\binom{N+1}2$ is even. For $1\le j<M$, $H_j$ is even by the reduction of $H$. We also have $G_1=(N+1)H_0$ and the other $G_j$ for $2\le j<M$ are even by \eqn{binplus}. Thus every term of index strictly between zero and $M$ has valuation greater than one at $u$. The same holds for all indices greater than $M$ by integrality.

Since $H_M$ is a unit, the root equation gives $H_Mu^M\equiv-H_0\modv$. Hence
\[
 G(\alpha)\equiv G_0-(G_M/H_M)H_0\modv.
\]
Using Lemma~\ref{ratio}, the residue of $(G(\alpha)/U-1)/2$ is
\[
 b+1+A_M=1+(b+1)^M=b^M .
\]
We have proved
\begin{equation}\label{single}
 \frac{G(\alpha)}{[b^N]}\equiv 1+2[b^M]\modv.
\end{equation}
If two values coincide, \eqn{value0} first gives equality of $b^N$ for the two classes. Now \eqn{single} gives equality of $b^M$. The $a$th iterate of Frobenius is injective on $\F$, so the classes coincide.

\subsection{Recovery from the mean when \texorpdfstring{$M=2$}{M equals 2}}
For a quadratic class as in Section~\ref{quadratic}, set
\[
 C_b=\frac{G(x+u_1)+G(x+u_2)}2.
\]
This element belongs to $K$ by symmetry. We need a congruence for it that retains two binary digits despite the division by two.

\begin{lemma}\label{mean}
For every quadratic class,
\begin{equation}\label{meanformula}
 C_b\equiv[b^N](1+2[b])\pmod4.
\end{equation}
\end{lemma}
\begin{proof}
Write $p_j=u_1^j+u_2^j$. We have $p_0=2$, $p_1=S$ and $p_j=Sp_{j-1}-Pp_{j-2}$ for $j\ge2$. In particular
\[
 p_2=S^2-2P\in4\OO,\qquad p_3=S^3-3SP\in4\OO.
\]
Since $S,P\in2\OO$, the recurrence gives $p_j\in8\OO$ for every $j\ge4$. Thus
\[
 C_b\equiv G_0+G_1S/2+G_2(S^2/2-P)+G_3(S^3-3SP)/2\pmod4 .
\]
By $G_1=(N+1)H_0$ and $3G_3=(N+1)H_2$ the sum of the linear and cubic contributions is
\[
 (N+1)\frac S2(H_0-PH_2)+G_3\frac{S^3}2\in4\OO
\]
by \eqn{HP}. The remaining correction is determined by
\[
 \res{\frac{S^2/2-P}{2}}=(t+1)^2+(t^2+t+1)=t,
 \qquad
 \res{G_2/U}=\frac{t+1}{t^2}.
\]
The first equality follows from Lemma~\ref{SP}. The second follows from \eqn{trans} and the odd case of \eqn{red}, since $\binom{N+1}2$ is odd. Finally \eqn{dup} with $m=N+1$ gives
\[
 \frac{G_0}{U}\equiv
 2x+1-2(N+1)+\frac23\binom{N+1}2\left(\frac1x+\frac1{x+1}\right)\pmod4 .
\]
Thus
\begin{equation}\label{constant}
 \res{\frac{G_0/U-1}{2}}=b+1+\frac1t .
\end{equation}
Combining these identities gives
\[
 \res{\frac{C_b/U-1}{2}}=b+1+\frac1t+t\frac{t+1}{t^2}=b.
\]
Equation \eqn{unit} now yields \eqn{meanformula}.
\end{proof}

\paragraph{Two ramified classes.}
The two points of a ramified class are conjugate over $K$. Their $G$-values are distinct by Proposition~\ref{same}. The nonidentity automorphism of the quadratic extension interchanges the two points and therefore interchanges their values, since $G\in K[X]$. Neither value is fixed, so neither lies in $K$. Each has degree two over $K$ and the other value is its unique distinct conjugate. If a value occurs in two ramified classes, the minimal polynomial of that value determines both conjugate values, so the means agree. Reducing \eqn{meanformula} first modulo two gives equality of $b^N$. Dividing out the common Teichm\"uller lift and comparing modulo four gives equality of $b$.

\paragraph{A ramified class and a split class.}
The values in a split class belong to $K$, whereas the values in a ramified class have degree two over $K$. The two sets are disjoint.

\paragraph{Two split classes.}
Here $u_i\in2\OO$. Since $G_1=(N+1)H_0\in2\OO$, we have $G(x+u_i)\equiv G_0\pmod4$. The condition $t^2+t+1=0$ gives $1/t=t+1$, and hence $b+1+1/t=b+t=b^2$. By \eqn{constant} and \eqn{unit},
\[
 \frac{G(x+u_i)}{[b^N]}\equiv1+2[b^2]\pmod4.
\]
Equality of two values implies equality of the two residues $b^N$ and then of the two squares $b^2$. Thus the two classes coincide.

\begin{proof}[Conclusion for plus at odd index]
Section~\ref{classes} and the nonintegral Newton edge establish simplicity of all roots of $H$. The values of $G$ at nonintegral roots have valuation $-w$ and those at integral roots are integral. Proposition~\ref{nonint} separates the former, and Proposition~\ref{same} separates points in the same integral class. The comparisons in this section separate all different integral classes. For $w=1$ there are no integral classes, so this includes $N=2$. Multiplication by two preserves equality of values. It follows that $F_{N+1}/2$ is Morse.
\end{proof}

\section{Minus branch at odd index}\label{integral}
Return to $\sigma=-1$. We now assume the minus branch is unmarked.
As proved at the end of Section 4, $H=F_N$ has only simple roots.
The letter $D$ without index denotes a displacement. The symbol
$\delta$ in the local comparison denotes a finite valuation.
\subsection{Taylor coefficients in a residue class}
\begin{lemma}\label{coeff}
Integral zeros of $H$ reduce to the $w-1$ possible residues $b\ne0,1$ satisfying $((b+1)/b)^w=1$. For such a residue let
\[
 c=b+1,\qquad t=bc,\qquad U_0=b^N=c^N.
\]
For any integral lift $y$ of $b$, $\overline{G(y)}=U_0$. Write $h_j=[Z^j]H(y+Z)$ and $g_j=[Z^j]G(y+Z)$. For $j=2^i$, $1\le i\le a$, we have
\[
 v(h_j)=a-i,\qquad
 \res{h_j/2^{a-i}}=U_0/t^j,\qquad
 \res{g_j/h_j}=A_j=b+c^j. \tag{M9}
\]
\end{lemma}
\begin{proof}
By \eqref{red}, $H$ reduces to $D_w^M$. The map $b\mapsto(b+1)/b$ identifies the zeros of $D_w$ with the nonidentity $w$-th roots of unity. If $w=1$ there are no integral points. In treating integral classes we therefore have $w\ge3$, $N>M$. By \eqref{red},
\[
 \res{G(y)}=bc(b^{N-1}+c^{N-1})=U_0.
\]
For $1\le j\le M$ and $2\le j\le M$, respectively,
\[
 v\binom Nj=a-v(j),\qquad
 v\binom{N+1}j=a-v(j(j-1)).
\]
Indeed $\binom{N-1}{l}$ is odd for $0\le l<M$ since the last $a$ binary digits of $N-1$ are ones. Extract $N/j$ and $N(N+1)/(j(j-1))$ from the respective coefficients. This gives lower bounds for the valuations of $h_j,g_j$ since the remaining polynomial factors are integral.

For $j=2^i$, the reduction of $F_{N-j}(y)$ is $U_0(b^{-j}+c^{-j})=U_0/t^j$, as $b^j+c^j=1$. For $F_{N+1-j}(y)$, \eqref{red} gives $tU_0(b^{-1-j}+c^{-1-j})$. Multiplying this by $t^j/U_0$ yields $b^{j+1}+c^{j+1}=b+c^j$. The quotient of binomial coefficients $(N+1)/(N+1-j)$ reduces to one, proving (M9).
\end{proof}

It will suffice to recover $t$ from the value. Indeed $X^2+X=t$ then recovers the residue up to adding one. Reflection of the second point, if necessary, puts both points in the same residue class without changing their values. We first show that distinct points in one class cannot have the same value.

\begin{lemma}\label{distance}
Let $\alpha,\alpha+D$ be distinct roots of $H$ reducing to $b$. Set $d=v(D)>0$ and $\delta=v(F_{N-1}(\alpha))$. Then either $d=1+\delta$ or $d=2^{-i}$ for $1\le i<a$. In these cases, respectively,
\[
 v\big(G(\alpha+D)-G(\alpha)\big)=
 \begin{cases}
 a+1+3\delta,&d=1+\delta,\\
 a-i+1,&d=2^{-i}.
 \end{cases} \tag{M10}
\]
\end{lemma}
\begin{proof}
Take $y=\alpha$. Then $h_0=g_1=0$ and $v(h_1)=a+\delta<\infty$ because $H'(\alpha)\ne0$. In the equation $\sum h_jD^j=0$, the candidates for the minimum valuation are
\[
 a+\delta+d,\qquad a-i+2^id\quad (1\le i\le a).
\]
Indeed an odd $3\le j\le M$ gives at least $a+jd>a-1+2d$. For even $j\le M$ not a power of two, put $i=v(j)$. Its bound $a-i+jd$ exceeds $a-i+2^id$. For $j>M$ we have $jd>Md$. The successive differences in the displayed list are $d-1-\delta$, then $-1+2^id$ for $1\le i<a$. They strictly increase. A minimum must occur at least twice, giving precisely the asserted possibilities.

\smallskip\noindent\emph{Case $d=1+\delta$.}
Since $g_2=N(N+1)F_{N-1}(\alpha)/2$, the quadratic term of the value difference has valuation $a-1+\delta+2d$. For $3\le j\le M$ the excess over this is at least
\[
 (j-2)d+1-\delta-v(j(j-1))
 =j-1-v(j(j-1))+(j-3)\delta>0.
\]
Only one of two consecutive integers is even, so $2^{v(j(j-1))}\le j<2^{j-1}$. For $j>M$ the excess is at least
\[
 (M-1)d-(a-1+\delta)=M-a+(M-2)\delta>0.
\]
This includes $M=2$. The quadratic term is uniquely minimal and gives the first line of (M10).

\smallskip\noindent\emph{Case $d=1/k$, $k=2^i$.}
For $H$ indices $k,2k$ alone give the minimum $L=a-i+1$. At powers of two the lower bounds for $G$ are the same. For a nonpower $2\le j\le M$ write $l=v(j(j-1))$. Then $j>2^l$, so $a-l+jd>a-l+2^ld\ge L$. For $j>M$, $jd>M/k=2^{a-i}\ge a-i+1$. The equation for $H$ gives residue $-1$ for $h_{2k}D^{2k}/(h_kD^k)$. Hence by (M9)
\[
 \res{\frac{G(\alpha+D)-G(\alpha)}{h_kD^k}}
 =A_k-A_{2k}=c^k+c^{2k}=t^k\ne0.
\]
This argument includes the possibility that one of $A_k,A_{2k}$ vanishes. It gives the second line of (M10).
\end{proof}

\subsection{A center for each residue class}
Put $x=1/([c/b]-1)$ and $U=x^N=(x+1)^N$. Indeed $\bar x=b$, $x+1=[c/b]x$ and $[c/b]^N=1$. Since $x/[b]\in1+2\OO$, squaring $a$ times and raising to the odd power $w$ gives $U\equiv[U_0]\pmod{2N}$.

\begin{lemma}\label{center}
At this center one has
\[
 \res{\frac{H(x)}{NU}}=\frac{t+1}{t^2},\qquad
 G(x)\equiv U\mc N,\qquad
 \res{F_{N-1}(x)/U}=\frac{t+1}{t^2}. \tag{M11}
\]
The last residue is unchanged if $x$ in $F_{N-1}$ is replaced by any integral lift of $b$.
\end{lemma}
\begin{proof}
For $H$ in the kernel expansion, $D_N(x)=0$. After division by $NU$ the next two terms reduce to $1/b+1/c=1/t$ and $1/b^2+1/c^2=1/t^2$. All indices $j\ge3$ after division by $N$ have coefficient valuation at least $j-1-v(j)\ge1$. For $G$, $D_{N+1}(x)=U$ and $D_N(x)=0$, and the remaining corrections are divisible by $N$. The index two coefficient is $N(N+1)k_2/2$. For $\ell\ge3$ factor $N(N+1)/(\ell(\ell-1))$ out of $\binom{N+1}\ell$, leaving the bound $a+\ell-1-v(\ell(\ell-1))\ge a+1$. Finally \eqref{red} gives $t(b^{-3}+c^{-3})=(t+1)/t^2$.
\end{proof}

\begin{lemma}\label{outer}
Let $\alpha=x+u$ be a critical point with $d=v(u)>0$. If $d<1/2$, then $d=1/k$ with $k=2^i$, $2\le i<a$, and for $L=a-i+1$,
\[
 v(G(\alpha)-[U_0])=L<a,\qquad
 \res{\frac{G(\alpha)-[U_0]}{2^LU}}=t^k. \tag{M12}
\]
If $d\ge1/2$, including $u=0$, then $v(G(\alpha)-[U_0])\ge a$.
\end{lemma}
\begin{proof}
Expand at $y=x$. In $H(x+u)$ the constant and linear terms have valuations at least $a$ and $a+d$. If $d<1/2$, the quadratic term has valuation $a-1+2d<a$. Among indices at least two the comparison in Lemma~\ref{distance} gives the stated $d$ and the two minimal indices $k,2k$. Dividing the critical equation by $2^LU$ and using (M9) gives
\[
 Y+Y^2=0,\qquad Y=\res{(u/[t])^k/2}\ne0,
\]
since $v(u^k)=1$. Thus $Y=1$. For $G-[U_0]$ the constant term has valuation at least $a$, and the linear contribution at least $a+d$ because $g_1=(N+1)H(x)$. As before each nonpower $j\le M$, $j\ge2$, gives $a-l+jd>a-l+2^ld\ge L$ for $l=v(j(j-1))$, and $j>M$ gives $jd>M/k\ge L$. Therefore the normalized residue is $A_kY+A_{2k}Y^2=t^k$.

For $d\ge1/2$ and $2\le j\le M$ the bound is $a-l+j/2\ge a-l+2^{l-1}\ge a$. For $j>M$, $jd\ge(M+1)/2>a$. This proves both assertions.
\end{proof}

The value recovers $U_0$ by reduction. If its difference from $[U_0]$ has valuation below $a$, this determines $i$, and (M12) determines $t$ by injectivity of Frobenius. Only the residue of $U$ enters the normalized expression. We may now restrict attention to $v(u)\ge1/2$.

\section{Quadratic extensions in the minus branch}
Keep the center $x$ of Section~\ref{integral} and assume $v(u)\ge1/2$. Define $z=\overline{u^2/(2[t]^2)}$. The quotient is integral even though $u$ need not belong to $K$.

\begin{lemma}\label{z}
The residue $z$ satisfies
\[
 \begin{cases}
 z=(t+1)/t^2,& M=2,\\
 z^2+z=(t+1)/t^2,&M\ge4.
 \end{cases} \tag{M13}
\]
For $M\ge4$ the two possibilities are $1/t$ and $(t+1)/t$.
\end{lemma}
\begin{proof}
Expand $H(x+u)/(NU)$. The constant term has the residue in (M11) and the linear term has positive valuation. For $2\le j\le M$ the lower bound after division is $j/2-v(j)$. It is positive for odd $j$. For $j=2^il$ with $l$ odd and $i\ge1$ it is $2^{i-1}l-i$, which vanishes only for $l=1$ and $i=1,2$. For $j>M$ the bound is $j/2-a>0$. By (M9) the terms of indices two and four give $z$ and $z^2$, respectively, as $N/2^a$ reduces to one. For $M=2$ the fourth term was already excluded. The two stated roots for $M\ge4$ satisfy the equation and differ by one.
\end{proof}

\begin{lemma}\label{conj}
If $t\ne1$, then $[K(\alpha):K]=2$. For the other conjugate $\alpha'=x+u'$ one has
\[
 v(\alpha'-\alpha)=1,\qquad \res{(\alpha'-\alpha)/2}=t+1.
\]
\end{lemma}
\begin{proof}
By (M13) $z\ne0$, so $v(u)=1/2$. The value group of $K$ is integral, hence $\alpha\notin K$. All automorphisms over $K$ preserve the valuation and act trivially on the residue field since it is already algebraically closed. In particular they fix $x$ and preserve $b,z$. For two conjugate points the residues of $u^2/(2[t]^2)$ and $u'^2/(2[t]^2)$ coincide. It follows that
\[
 v\big((u'-u)^2\big)>1,
\]
since $v(u'^2-u^2)>1$ and $v(2u(u'-u))\ge2$. This last argument holds also for $z=0$ provided $v(u),v(u')\ge1/2$.

Write $D=\alpha'-\alpha\ne0$. By (M11), $\delta=0$. Lemma~\ref{distance} and $v(D)>1/2$ give $v(D)=1$. Take $y=\alpha$ and divide the equation $H(\alpha+D)=0$ by $2h_2D$:
\[
 0=\frac{h_1}{2h_2}+\frac D2+
 \sum_{j\ge3}\frac{h_jD^{j-1}}{2h_2}.
\]
We have $v(2h_2)=a$. For $3\le j\le M$ each summand has valuation at least $j-1-v(j)>0$, and for $j>M$ at least $j-1-a\ge M-a>0$. By (M9) and (M11) the first term has residue $((t+1)/t^2)/(1/t^2)=t+1$. This proves the assertion about $D/2$.

Two different conjugates other than $\alpha$ would now differ by an element of valuation greater than one. Lemma~\ref{distance} excludes this since $\delta=0$ for the whole class. Separability identifies the degree with the number of conjugates, which must therefore be two.
\end{proof}

\begin{lemma}\label{invariants}
For $t\ne1$ and $v(u)\ge1/2$, the critical value determines both residues
\[
 J=\frac{t^2z}{(t+1)^2},\qquad W=\frac{(t+1)^3}{t^2}.
\]
\end{lemma}
\begin{proof}
Lemmas~\ref{distance} and \ref{conj} show that $G(\alpha')\ne G(\alpha)$. Consequently $K(G(\alpha))=K(\alpha)$, since this is a quadratic extension and the value is not fixed by conjugation. Put $S=u+u'$ and $P=uu'$ in $K$. Since $S=D+2u$ and $P=u^2+uD$, Lemma~\ref{conj} gives $\overline{S/2}=t+1$ and $\overline{P/2}=t^2z$.

The field is generated by a square root of $S^2-4P$, equivalently by a square root of $1-2A$ where $A=2P/S^2\in\OO$. If two such quadratic fields agree, the ratio of their radicands is a square $q^2$ in $K$. Indeed, writing one square root in the basis of the other, the mixed coefficient in its square must vanish, and the root does not belong to $K$. Then $\bar q=1$, so $q\in1+2\OO$ by discreteness and $q^2\equiv1\pmod4$. Hence the radicands agree modulo four and determine the same residue
\[
 J=\res{2P/S^2}=t^2z/(t+1)^2. \tag{M14}
\]
By (M10) the difference of conjugate values has valuation $a+1$. The unique term of least valuation is quadratic. After division by $2NU$ this gives
\[
 W=\res{\frac{G(\alpha')-G(\alpha)}{2NU}}
 =\res{(N+1)\frac{F_{N-1}(\alpha)}U(D/2)^2}
 =\frac{(t+1)^3}{t^2}. \tag{M15}
\]
The common value determines its only other conjugate over $K$ and also the residue $U_0$ of $U$. Thus even different choices of centers give the same $W$ for equal values.
\end{proof}

\subsection{Recovering the class}
For $M=2$ we have $J=1/(t+1)$ by (M13), which determines $t$. For $M\ge4$ substitution gives
\[
 \begin{array}{c|cc}
 z&J&J^2W\\\hline
 1/t&t/(t+1)^2&1/(t+1)\\
 (t+1)/t&t/(t+1)&t+1
 \end{array}
\]
The last column is injective within either row. If $t$ in the first row and $t'$ in the second give equal invariants, then $t'=t/(t+1)$. Equality of $J$ forces $t/(t+1)^2=t$, impossible for nonzero $t$ in characteristic two.

It remains to separate the class $t=1$. Here (M11) gives $\delta>0$. Suppose a point $\alpha$ in this class and a point of the preceding quadratic type have a common value. Extend the nonidentity conjugation of the latter field to an automorphism $\sigma$ of the algebraic closure over $K$. It moves the common value and therefore moves $\alpha$. The estimate for $(u'-u)^2$ in Lemma~\ref{conj} applies even when $z=0$, giving $v(\sigma\alpha-\alpha)>1/2$. By Lemma~\ref{distance} this valuation equals $1+\delta$, and
\[
 v(G(\sigma\alpha)-G(\alpha))=a+1+3\delta>a+1.
\]
The quadratic pair with $t\ne1$ gives exactly $a+1$ for the same difference, a contradiction. Two points of the exceptional class already have the same $t$. Together with Lemma~\ref{outer} this recovers $t$ in every integral case. Reflecting if needed and applying Lemma~\ref{distance} proves the integral assertion of the theorem.

\section{Negative valuations in the minus branch}
\begin{lemma}\label{layers}
For $k=2^s$, $0\le s<a$, exactly $k$ roots $\alpha$ of $H$ have valuation $-1/k$. These exhaust the nonintegral roots. They satisfy $\overline{\alpha^{-k}/2}=1$ and $v(G(\alpha))=-N/k$.
\end{lemma}
\begin{proof}
Recall $e_\ell=F_\ell(0)$. We have $e_0=0$, $e_1=1$ and $e_\ell$ is a unit for positive even $\ell$ by \eqref{red}. For odd $\ell>1$ only integrality of $e_\ell$ will be used.
No vanishing of these coefficients is assumed. Now
\[
 Y^NH(1/Y)=\sum_{\ell=1}^N\binom N\ell e_\ell Y^\ell.
\]
For $1\le\ell\le M$ the coefficient valuations are at least $a-v(\ell)$, with equality at powers of two. The segments between $(2^s,a-s)$ and $(2^{s+1},a-s-1)$ have slopes $-1/2^s$. At every interior integer $v(\ell)<s$, placing the coefficient strictly above the segment. All subsequent valuations are nonnegative. The Newton polygon theorem therefore gives the stated layers from all negative slopes, excluding the root $Y=0$.

At $Y=1/\alpha$ only indices $k,2k$ are minimal, both of valuation $a-s+1$. Their coefficients reduce to one after removing their respective powers of two. Dividing by the term of index $k$ yields $\overline{Y^k/2}=1$. Consequently the ratio of two roots in the same layer reduces to one by injectivity of the $k$-th power map. The leading coefficient of $G$ is the unit $N+1$ and all lower coefficients are integral. Thus the leading term dominates at every point of negative valuation.
\end{proof}

The values separate different layers and also separate the nonintegral roots from the integral ones. The layer $k=1$ consists of $1/2$ by reflection and uniqueness. For $k\ge2$ take $\beta=\alpha(1+z)\ne\alpha$ in the same layer, $d=v(z)>0$. In this section $h_j,g_j$ denote the coefficients of $Z^j$ in
\[
 \mathcal H(Z)=\alpha^{-N}H(\alpha(1+Z)),\qquad
 \mathcal G(Z)=\alpha^{-N-1}G(\alpha(1+Z)).
\]

\begin{lemma}\label{normalized}
For $1\le j\le k$ put $i=v(j)$. The first formula below is valid in this range and the second for all larger indices:
\[
 v(h_j)=a-i+2^i/k,\qquad
 v(h_j)\ge a-s+1\ \text{for }j>k. \tag{M16}
\]
\end{lemma}
\begin{proof}
The Taylor expansion gives
\[
 h_j=\binom Nj\sum_{\ell=1}^{N-j}\binom{N-j}{\ell}e_\ell\alpha^{-\ell}.
\]
For $j\le k$ we have $v(N-j)=i<a$ and $N-j\ge k$. If $\ell<2^i$ the inner binomial coefficient is even, giving at least $1+\ell/k>2^i/k$. At $\ell=2^i$ the coefficient is odd, since the corresponding binary digit of $N-j$ is one, and $e_{2^i}$ is a unit. For $\ell>2^i$ we already have $\ell/k>2^i/k$. This proves the equality by uniqueness of the minimum and $v\binom Nj=a-i$. For $j>k$ rewrite each summand including the outer factor as $\binom N\ell e_\ell\alpha^{-\ell}\binom{N-\ell}j$. The first three factors have combined valuation at least the minimum in Lemma~\ref{layers}, proving the inequality.
\end{proof}

\begin{proposition}
Two distinct points in the same nonintegral layer can have equal values only if $\beta=1-\alpha$.
\end{proposition}
\begin{proof}
We have $h_0=g_1=0$ and $\mathcal G'=(N+1)\mathcal H$. In $\mathcal H(z)=0$ the terms of indices $j>k$ have valuations at least $a-s+1+jd>a-s+1+kd$, the latter being the valuation at $k$. For $j\le k$ and $j>2^i$ with $i=v(j)$, (M16) gives an excess of $(j-2^i)d>0$ over the term at $2^i$. Thus the candidates are
\[
 a-i+2^i(1/k+d)\qquad (0\le i\le s).
\]
Successive differences are $-1+2^i(1/k+d)$ and strictly increase. A repeated minimum requires $d=1/j-1/k$ for $j\in\{1,2,4,\ldots,k/2\}$. Only indices $j,2j$ attain it.

\smallskip\noindent\emph{First case: $j<k/2$.}
Then $1/(2j)<d<1/j$. For even $2\le l\le N$ we have
\[
 g_l=\binom{N+1}l\alpha^{-(N+1-l)}F_{N+1-l}(\alpha).
\]
The index $N+1-l$ is odd. Its leading coefficient is a unit, hence the leading term dominates, giving
\[
 v(g_l)=v\binom{N+1}{l}+1/k\ \ge\ a-v(l)+1/k .
\]
Here $\binom{N+1}l=\frac{N(N+1)}{l(l-1)}\binom{N-1}{l-2}$ and equality holds for $l\le M$. At $l=2^i$ the bounds including $z^l$ have successive differences $-1+2^id$. Thus the unique minimum among even terms occurs at $l=2j\le k$, where the bound is attained. For $l>2^{v(l)}$ the bound strictly exceeds that for $2^{v(l)}$.

For odd $l\ge3$ we have $lg_l=(N+1)h_{l-1}$. If $l-1\le k$, put $q=2^{v(l-1)}\ge2$. By (M16) the valuation of the term at $l$ exceeds that at $q$ by
\[
 (q-1)/k+(l-q)d>0.
\]
If $l-1>k$, its excess over the term at $k$ is at least $1-1/k+(l-k)d>0$. Therefore $\mathcal G(z)-\mathcal G(0)$ has a unique minimal term and the values are different.

\smallskip\noindent\emph{Second case: $j=k/2$.}
Now $d=1/k$ and $B=\beta-\alpha$ is a unit. In $\mathcal H(B/\alpha)=0$ only indices $k/2,k$ are minimal. Divide by the first of these terms and reduce to obtain
\[
 1+\lambda\bar B^{k/2}=0,\qquad
 \lambda=\overline{h_k/(h_{k/2}\alpha^{k/2})}\ne0.
\]
The coefficient depends only on $\alpha$ and the nonzero solution is unique. The reflected point $1-\alpha$ belongs to this layer and gives $B=1-2\alpha$ of residue one, since $1-1/k>0$. Thus $\bar B=1$ and $v(1-\beta-\alpha)>0$. Unless $1-\beta=\alpha$, the relative displacement of $1-\beta$ from $\alpha$ has valuation strictly greater than $1/k$. This is the first case, which excludes equal values. Since $G(1-\beta)=G(\beta)$, equality forces $\beta=1-\alpha$.
\end{proof}

\paragraph{Completion of sufficiency.}
For odd index in minus, different negative-valuation layers have
different value valuations. The integral comparison and the last
proposition allow only reflection, which always gives equal values.
Together with the plus argument and Sections 2--4 this proves
the forward implication of Theorem~\ref{main} for all degrees.
\section{Necessity and exact rational certificates}\label{converse}
A surviving congruence is only a necessary condition for a collision.
We now realize every surviving \emph{cell and sign} in characteristic
zero. The index of the witness need not be the least index surviving
an individual modular test.

\subsection{Two mechanisms}
Let $g$ be any root of $g^3+g^2-2g-1=0$, let $\omega$ be a primitive
cube root of unity and put $D=1+2\omega$, so $D^2=-3$.
The cubic has no rational root, hence is irreducible. The field
$\Q(g)$ has degree three and cannot contain the quadratic field
$\Q(\omega)$. The compositum has degree six with basis
$1,g,g^2,\omega,g\omega,g^2\omega$.
For integers $h_i$ set
\[
 h=h_0+h_1g+h_2g^2,\qquad
 \alpha=h+(2h-1)\omega=\tfrac12+D(h-\tfrac12).
\]
Conjugation fixing $g$ and interchanging $\omega,\omega^2$ sends
$\alpha$ to $1-\alpha$. For rational moments, define $V_j\in\Q(g)$ by
\[
 F_j(\alpha)=
 \begin{cases}
 V_j,&\sigma(-1)^j=1,\\
 D V_j,&\sigma(-1)^j=-1.
 \end{cases}
\]
The reflection identity proves that these elements exist. Write $[V]_i$
for the coefficient of $g^i$ in the basis $1,g,g^2$.

All rows below have even index $r$. In the first twelve rows the sign
is minus and $h$ is an integer. Impose $V_r=V_{r-1}=0$. These are
two rational equations, since both coordinates lie in $\Q$ in this
case. They give distinct reflected critical points with value zero:
$2h-1\ne0$, and $F_r'=rF_{r-1}$. The normalized degree $r-1$ is odd.

In the other eight rows $h\notin\Q$. Impose the five rational equations
\[
 [V_r]_1=[V_r]_2=[V_{r-1}]_0=[V_{r-1}]_1=[V_{r-1}]_2=0 .
\]
There are three distinct embeddings of $\Q(g)$ over $\Q$, each extending
with $\omega$ fixed. Since $h$ generates the cubic field, their images
of $\alpha$ are distinct. All are critical, with the same value because
$V_r$ is rational. Three distinct points cannot form one reflection
orbit. In fact none of these three is the reflection of another:
if two images of $h$ summed to one, its third image would equal
$\operatorname{Tr}(h)-1\in\Q$, contrary to irreducibility. The direct
check below also verifies nonvanishing of their common value.

\subsection{Linear systems and signed minors}
Let $q=2$ or $5$ be the number of equations. Set $m_i=0$ for $i>q$.
All equations are affine-linear in $m_1,\ldots,m_q$.
To compute them entirely over the integers, for $j>0$ use
\[
 k_j=\frac{(-2)^j}{2}\left(1+
 \sum_{i=1}^{\min(q,\lfloor j/2\rfloor)}
 (-1)^i\left(\binom{j-i}{i}+\binom{j-i-1}{i-1}\right)m_i\right).
\]
Indeed $s_1=1,s_2=1-2u$ for $u=Y(1-Y)$. For $j\ge3$ the coefficient
recursion for $s_j=s_{j-1}-us_{j-2}$ follows by Pascal's identity
on the two displayed binomial coefficients separately, with invalid
lower indices interpreted as zero. For $j=0$ use $k_0=1$.
Reduce products by $g^3=1+2g-g^2$ and $\omega^2=-1-\omega$.
In the antisymmetric case the coefficient vector of $DV_j$ has its last
three entries twice its first three, so the first three always yield
$V_j$ without division.

The table specifies initial integers $a_0,b_0$. Write
\[
 A=\begin{cases}16&(\sigma=-1),\\32&(\sigma=1),\end{cases}
 \quad a'=a_0+Az_1,\qquad b'=b_0+8z_2,\]
\[ m_1=(1-a')/2,\quad m_2=(1-2a'+b')/2 .
\]
For $3\le i\le q$ put $m_i=z_i$. Since $a_0,b_0$ are odd,
all coefficients of this change are integers. Write the ordered
equations above as $C_0+\sum_{i=1}^q C_i z_i=0$, with column vectors
$C_i\in\Z^q$. More explicitly, if the original columns in the moment
coordinates are $B_0,\ldots,B_q$, then
\[
\begin{aligned}
 C_0&=B_0+(1-a_0)B_1/2+(1-2a_0+b_0)B_2/2,\\
 C_1&=-AB_1/2-AB_2,\qquad C_2=4B_2,\qquad C_i=B_i\quad(i\ge3).
\end{aligned}
\]
Define $\Delta_i=(-1)^i\det(C_0,\ldots,\widehat C_i,\ldots,C_q)$.
Expansion along a duplicate row gives $\sum_i\Delta_i C_i=0$.
The last column of Table~\ref{wtable} records $v(\Delta_i)$ in order,
starting at zero.
\begin{table}[htbp]
\centering\small
\caption{Exact witness inputs and valuations of signed maximal minors.
The degree is $r$ for plus and $r-1$ for minus.}\label{wtable}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{crrrrl}
\toprule
$\sigma$&$r$&$a_0$&$b_0$&$(h_0,h_1,h_2)$&$(v(\Delta_i))_{i=0}^q$\\
\midrule
$-$&6&3&3&$(234,0,0)$&$(11,13,16)$\\
$-$&6&3&7&$(202,0,0)$&$(11,11,14)$\\
$-$&6&11&1&$(250,0,0)$&$(11,12,13)$\\
$-$&6&11&5&$(218,0,0)$&$(11,11,13)$\\
$-$&12&1&5&$(220,0,0)$&$(11,11,14)$\\
$-$&12&5&3&$(212,0,0)$&$(11,11,15)$\\
$-$&12&9&1&$(76,0,0)$&$(11,11,18)$\\
$-$&12&13&7&$(100,0,0)$&$(11,12,14)$\\
$-$&18&11&3&$(230,0,0)$&$(13,14,18)$\\
$-$&18&11&7&$(102,0,0)$&$(13,14,14)$\\
$-$&24&1&1&$(120,0,0)$&$(12,13,15)$\\
$-$&24&9&5&$(168,0,0)$&$(12,13,15)$\\
\midrule
$-$&84&5&1&$(502,193,266)$&$(40,44,41,42,42,40)$\\
$-$&336&9&3&$(882,289,826)$&$(39,40,39,44,44,44)$\\
$-$&588&13&5&$(142,673,682)$&$(37,37,37,40,40,37)$\\
$-$&840&1&7&$(5194,7361,4826)$&$(40,41,41,48,48,46)$\\
\midrule
$+$&462&17&1&$(214,3743,3924)$&$(38,38,40,43,43,39)$\\
$+$&1470&1&5&$(1286,223,948)$&$(38,39,38,42,42,38)$\\
$+$&966&25&3&$(76974,249343,253700)$&$(48,50,48,56,53,49)$\\
$+$&1974&9&7&$(478,831,356)$&$(41,41,44,46,43,41)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{witness}
The data of Table~\ref{wtable} give a counterexample in each marked
branch of Theorem~\ref{main}.
\end{proposition}
\begin{proof}
The finite integer calculations in \texttt{Appell-Converse.py}
evaluate the columns by Horner's rule and the minors by cofactor
expansion, checking every valuation against Table~\ref{wtable}.
In particular $\Delta_0\ne0$ and $v(\Delta_i)\ge v(\Delta_0)$.
Thus $z_i=\Delta_i/\Delta_0$ solves the equations and belongs to
$\Q\cap\Z_2$. So do all the moments, including $m_1,m_2$ because
$a',b'$ are odd. The cell is $(2a_0\bmod32,8b_0\bmod64)$.
No finite extension of the moment sequence is required: its entire
tail has already been set to zero. The projection onto invariant
polynomials in Section 1 therefore gives the required functional.

For transparency, an alternative exact algorithm for the final
substitution is given below. The twelve two-equation rows have the
twelve zero-test cells of Section 4. The next four give
$(10,8),(18,24),(26,40),(2,56)$, adding precisely the four missing
minus cells. The last four give $(2,8),(2,40),(18,24),(18,56)$.
These are exactly the claimed exclusions.
\end{proof}

\paragraph{Direct verification in centered coordinates.}
The data file records $m_i=p_i/q_0$ with common nonzero signed
denominator $q_0=2\Delta_0$. Set $p_0=q_0$. For $\ell\ge0$ put
\[
 U_\ell=\sum_{i=0}^{\min(q,\ell)}\binom{\ell}{i}(-4)^i p_i
 =q_0 L((1-2Y)^{2\ell})/2.
\]
Odd centered moments vanish. With $v_h=2h-1$ form
\[
 Z_n=\sum_{2\ell\le n}\binom n{2\ell}2^{2\ell}U_\ell
                 (1+Dv_h)^{n-2\ell}=A_n+DB_n.
\]
Here $A_n,B_n$ lie in $\Z[g]$. Direct expansion of the two arguments of
$D_n(\alpha-2Y)$ gives
\[
 2^n q_0F_n(\alpha)=Z_n+\sigma(-1)^n(A_n-DB_n).
\]
Indeed $2(\alpha+1-2Y)=1+Dv_h+2(1-2Y)$, whereas the second
argument has $-1$ in place of $1$. Hence the relevant component is
$A_n$ for a symmetric value and $B_n$ for an antisymmetric value.
The standalone script \texttt{Check-Witnesses.py} checks the cell
and integrality from the stored fractions, evaluates these expressions
at $n=r-1,r$, and verifies all required zero and nonzero components.
This calculation uses neither the original columns nor their determinants.

\paragraph{A small example.}
Writing $x=X-1/2$, the degree-five minus polynomial is
\[
 x^5+(20a_2-55/6)x^3+(40b_4-55a_2+361/16)x .
\]
This follows by substituting the first five moments in $F_6^-/6$.
The discriminant of the quadratic in $x^2$ after removing $x$ is
$\frac89(450a_2^2-165a_2-180b_4-7)$. For
$a_2=245357/15$, $b_4=10033117997/15$ it vanishes, and the
coefficient of $x^3$ is nonzero. The two noncentral double roots
give coinciding critical values. The cell is $(6,24)$.
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Sufficiency was proved in Sections 2--13. Proposition~\ref{witness}
gives necessity. The two excluded sets have cardinalities four and
sixteen and intersection of cardinality three. This proves all counts.
\end{proof}

\begin{corollary}[Coordinatewise sharpness]
Neither coordinate modulus can be halved, even if the other modulus is
kept unchanged, for the classification of simultaneous guarantees.
\end{corollary}
\begin{proof}
Compare $(6,8)$ with $(22,8)$, then $(26,8)$ with $(26,40)$.
In each comparison the first cell has both guarantees and the second
does not. The reduced data would identify the two cells.
\end{proof}

\section{Individual kernels and explicit families}\label{generic}
\begin{theorem}[Simultaneous good choices]
In every cell, rational moment sequences that are good in both branches
in all degrees are dense for the product dyadic topology. In fact the
set of good choices in the space of all moment sequences has full
product Haar measure in every cell.
\end{theorem}
\begin{proof}
Let $c_i^\sigma=\PP_i^\sigma(1/2)$. Only even indices occur in
the centered generating kernels, and for $j\ge1$
\[
 c_{2j}^\sigma=(-4)^jm_j+
       \text{a rational polynomial in }m_1,\ldots,m_{j-1}.
\]
This follows by expanding $L((1-2Y)^{2j})/2$ as above and multiplying
by the centered factor with constant coefficient one. The centered
polynomial of degree $n$ is $\sum_{2i\le n}\binom n{2i}
c_{2i}^\sigma x^{n-2i}$. Its critical points and equality of their
values are unaffected by its constant term.

Fix the first $j-1$ moments. At step $j$ the two degrees to treat are
$2j+1$ and $2j+2$. In odd degree $m_j$ varies the coefficient of $x$
with nonzero slope. In even degree it varies the coefficient of $x^2$
with nonzero slope, modulo constants. All higher-degree terms are
already fixed. The even problem reduces to a monic polynomial $H$
in $Z=x^2$ of degree $j+1$. Its necessary and sufficient conditions
are that $H$ be Morse, $H'(0)\ne0$ and $H(0)$ not be a critical
value of $H$. Indeed the derivative is $2xH'(x^2)$, and the only
two points with a given nonzero square are a reflected pair.

For a fixed monic $f$ of degree $d\ge2$, all but finitely many
$T$ give $f(X)+TX$ Morse, with zero a regular point and its image
a regular value. To prove this, write $g=f+TX$. Exclude the zeros of
the leading-coefficient-normalized discriminant of $g'$ (use one
for a linear derivative), of $g'(0)$, of the discriminant in $Y$
of $\operatorname{Res}_X(g',Y-g)$, and of that resultant at $Y=g(0)$.
These are polynomial tests in $T$. They are not identically zero:
take $T=R^{d-1}$ and scale to $R^{-d}g(RX)$. Its limit as $R$
tends formally to infinity is $X^d+X$. The derivative has $d-1$
distinct nonzero roots $\xi$ with values $(1-1/d)\xi$, all distinct
and nonzero. The tests therefore have nonzero constant terms as
functions of $R^{-1}$ for the scaled polynomial. Affine changes of
input and output preserve the tests of nonvanishing, with the marked
point zero fixed by the scaling. This argument works over any
characteristic-zero coefficient field.

Thus each step forbids only finitely many $m_j$ for all four tests
together. In any nonempty relative open set of a cell, choose a product
of open balls contained in that set, restricting the first two moments
enough to preserve the cell. Each such ball contains infinitely many
rational dyadic integers. Choose successively outside the finite
exceptional sets. Later moments preserve earlier choices of critical
data. Degree two is automatic. For the measure assertion each failure
at step $j$ is measurable by the polynomial tests and its section over
fixed earlier moments is finite. Fubini's theorem gives measure zero,
also after restriction to a cell of positive measure. Take the countable
union over $j$.
\end{proof}

\subsection{Bernoulli and Euler specializations}
Use the conventional series $ze^{Xz}/(e^z-1)$ and
$2e^{Xz}/(e^z+1)$ for $B_n(X)$ and $E_n(X)$. Take
$L(Y^j)=2(-1)^j B_j(0)$. Then $K(z)=2z/(e^{2z}-1)$ and
$e^zK(z)$ is even, equivalent to reflection invariance by comparing
centered moments. The two branches are exactly $B_n$ and $E_n$.
To see that this functional is admissible, write
\[
 m_i=(-1)^i\sum_{j=0}^{i}\binom ij B_{i+j}(0).
\]
For $i=1$ the answer is $1/3$. For $i\ge2$ odd Bernoulli numbers
of index greater than one vanish, and $2B_{2k}(0)$ is an odd dyadic
integer for $k\ge1$ by the von Staudt--Clausen theorem \cite{DLMF}.
The sum of the binomial coefficients contributing even indices is
$2^{i-1}$, which is even. Hence $2m_i$ is even. Here
$a_2=1/3$, $b_4=-1/15$, giving $(22,8)$. The plus result recovers
the Bernoulli critical-value conclusion in \cite{Odd,Even}.
The minus failure already occurs at $E_5=(X-1/2)(X^2-X-1)^2$.
Also $E_6=1+(X^2-X-1)^3$. The individual result for the other
Euler degrees is proved in \cite{Euler}. The cell theorem does not
classify each degree of a failing kernel.

\subsection{A family of consecutive and alternating sums}
For a positive even integer $A$, put $J=A/2$ and
\[
 L(f)=\frac{2}{A}\sum_{y=1-J}^{J} f(y).
\]
Reflection permutes these integers. For $i\ge1$,
$m_i=J^{-1}\sum_{y=1}^J (y(1-y))^i$.
We check divisibility by $2^e$ where $e=v(J)$. If $e=0$ it is
automatic. Every term is even for $e=1$. Suppose the sum over
any interval of $2^{e-1}$ consecutive integers is divisible by
$2^{e-1}$, where $e\ge2$. Pair the two halves of an interval of
length $2^e$. For $p(Y)=(Y(1-Y))^i$,
\[
 p(y+2^{e-1})\equiv p(y)+2^{e-1}p'(y)\pmod{2^e}.
\]
The derivative modulo two is constant on integers, one for $i=1$
and zero otherwise. Its sum over the first half is even. The induction
and partition into intervals give the asserted integrality.

For $j>0$, $k_j=A^{-1}\sum_{y=1-J}^J(-2y)^j$.
Summing squares and fourth powers gives
\[
 k_2=(A^2+2)/3,\qquad k_4=(3A^4+20A^2-8)/15 .
\]
Indeed the sums of $y^{2i}$ here are twice the sums up to $J$ minus
$J^{2i}$. Pair consecutive shifts in the two definitions to obtain
\[
 S_{n,A}=\frac1{2A}\sum_{j=-A}^{A-1}(X+j)^n,\qquad
 T_{n,A}=\frac1{A(n+1)}\sum_{j=-A}^{A-1}(-1)^{j+1}(X+j)^{n+1}.
\]
They are $\PP_n^+$ and $\PP_n^-$ respectively. The geometric
series also gives $K(z)=\frac{2z}{e^{2z}-1}\frac{\sinh(Az)}{Az}$.
Multiplication by the two branch factors, or formal integration,
therefore identifies them with
\[
 \frac{B_{n+1}(X+A)-B_{n+1}(X-A)}{2A(n+1)},\qquad
 \frac{E_{n+1}(X+A)-E_{n+1}(X-A)}{2A(n+1)}.
\]
The difference formulas extend to any nonzero parameter. In the
sine-polynomial notation of Kim and Ryoo \cite{Kim} they are obtained
by setting the second variable to $\mathrm i A$ and dividing the
index $n+1$ polynomial by $\mathrm i A(n+1)$. This follows from
$\sin(\mathrm i Az)=\mathrm i\sinh(Az)$.

\begin{corollary}\label{sums}
For $A\equiv4\bmod8$, both $S_{n,A}$ and $T_{n,A}$ are good in every
degree $n\ge2$. In particular this holds for the two eight-term sums
with $A=4$. For positive $A\equiv0\bmod8$ the same conclusion holds for
$S_{n,A}$.
\end{corollary}
\begin{proof}
In the first case $A^2\equiv16\bmod32$ and $20A^2\equiv0\bmod64$.
The cell is $(6,8)$. In the second it is $(22,8)$. Read off the
guaranteed signs in Theorem~\ref{main}.
\end{proof}

\subsection{Archimedean location of the zeros}
For comparison, allow any real $A>0$ in the two difference formulas,
including parameters outside the dyadic moment model.
We give a direct finite-difference argument in the spirit of
Katkova, Tyaglov and Vishnyakova \cite{KTV}.
\begin{proposition}
Every zero of every $S_{n,A}$ lies on $\operatorname{Re}X=1/2$
if and only if $2A$ is a positive integer. For $T_{n,A}$ the analogous
condition is $A$ a positive integer. These zeros are simple in positive
degree except for $S_{n,1/2}=(X-1/2)^n$ when $n\ge2$.
In the simple cases consecutive degrees strictly interlace along
the line.
\end{proposition}
\begin{proof}
For sufficiency let $d=2A$. The identities
$B_j(X+1)-B_j(X)=jX^{j-1}$ and
$E_j(X+1)+E_j(X)=2X^j$ follow from the generating series.
Telescoping gives the sum of $d$ consecutive powers starting at
$X-A$ in the first case, with weight $1/d$, and $d$ alternating
powers starting with a negative sign in the second, with weight
$1/(A(n+1))$ for even $d$. In terms of the shift $Lf(X)=f(X+1)$
(the letter $L$ here denotes only this operator), the two masks are
$(L^d-1)/(L-1)$ and $(L^d-1)/(L+1)$, acting on $(X-A)^n$ and
$(X-A)^{n+1}$ respectively. Both factor into $d-1$ operators
$L-\zeta$ with $|\zeta|=1$. The second mask has a single factor
$L-1$, which lowers the degree by one.

If the zeros of a nonconstant $f$ are $c+\mathrm i y_j$ with $c,y_j$
real, counted with multiplicity, a zero of $(L-\zeta)f$ must satisfy
$|f(X+1)|=|f(X)|$. Neither factor vanishes there. Comparing the
distances to each zero puts $X$ on the line $\operatorname{Re}X=c-1/2$.
For $X=c-1/2+\mathrm i y$,
\[
 \frac{f'(X+1)}{f(X+1)}-\frac{f'(X)}{f(X)}
 =\sum_j\frac1{1/4+(y-y_j)^2}>0.
\]
Thus every resulting zero is simple. Iteration gives the line
$A-(d-1)/2=1/2$. An empty first mask gives the stated exception.
After rotation, the Appell derivative identity and Rolle's theorem
give strict interlacing.

For necessity write $P_n$ for either family and
$H_n(Y)=\mathrm i^{-n}P_n(1/2+\mathrm iY)$. These are real monic
Appell polynomials of alternating parity. Write $c_j=H_j(0)$.
If all roots are real, the nonzero roots occur in pairs $\pm y_i$
with $y_i>0$. Comparing the coefficient of $Y^{n-2}$ gives
$\sum_i y_i^2=-\binom n2 c_2$ for $n\ge2$.
The reversed scaled polynomial is
\[
 (z/n)^n H_n(n/z)=
 \prod_i(1-y_i^2z^2/n^2)
 =\sum_{j=0}^n\binom nj c_j(z/n)^j .
\]
Its absolute value is at most $\exp(|c_2||z|^2/2)$.
On every circle of radius $R$, Cauchy's coefficient bound and
$n\to\infty$ give $|c_j|/j!\le\exp(|c_2|R^2/2)R^{-j}$.
Consequently the series of the $c_j$ is entire. Its germ at zero is
respectively
\[
 \frac{\sin(Az)}{2A\sin(z/2)},\qquad
 \frac{\sin(Az)}{Az\cos(z/2)} .
\]
Removing the first possible positive pole at $2\pi$ or at $\pi$
forces $2A\in\Z$ or $A\in\Z$, respectively.
\end{proof}

\section{Fibers, fields and monodromy}\label{conseq}
These conclusions apply to any individual good branch polynomial,
in particular to every guaranteed sign in Theorem~\ref{main}. Work
over a characteristic-zero field $k$ containing the coefficients.
By a regular value we mean a value at which every preimage is simple.

\begin{theorem}\label{fibers}
For odd $n\ge3$ a good polynomial $P=\PP_n^\sigma$ is Morse.
For even $n=2d$ write $P(X)=Q((X-1/2)^2)$, with $Q$ monic of degree $d$.
Then $Q'(0)\ne0$, $Q(0)$ is a regular value of $Q$, and $Q$ is Morse
when $d\ge2$. There are exactly $d$ finite critical values of $P$.
The value $Q(0)$ has one double preimage, and each other critical
value has two double preimages. All remaining preimages are simple.
In odd degree each critical fiber has just one double preimage.
\end{theorem}
\begin{proof}
Odd degree is immediate from goodness. In even degree the centered
polynomial is even and
$P'(X)=2(X-1/2)Q'((X-1/2)^2)$. Simplicity at the midpoint forces
$Q'(0)\ne0$. The nonzero roots of $Q'$ lift to pairs of simple critical
points, so they themselves are simple. Distinct roots give different
pairs and therefore distinct values. None of these equals the midpoint
value. This proves all assertions, since a simple zero of a derivative
gives local multiplicity exactly two. Reversing the argument proves
the converse criterion on $Q$ as well.
\end{proof}

\begin{corollary}
Every shift $P-c$ has at least $n-2$ simple roots in odd degree and
at least $n-4$ in even degree. For a monic polynomial $f$ of degree
$l$ let $D_f(T)=\Disc_X(f(X)-T)$. For odd good $P$ this discriminant
is squarefree. For even good $P$,
\[
 D_P(T)=C\,(T-Q(0))D_Q(T)^2,\qquad C\in k^\times ,
\]
where $D_Q$ is squarefree and $D_Q(Q(0))\ne0$. Use $D_Q=1$ if $d=1$.
\end{corollary}
\begin{proof}
Count the roots in Theorem~\ref{fibers}. For $l\ge2$ the resultant
identity gives
\[
 D_f(T)=(-1)^{l(l-1)/2}l^l\prod_{f'(\alpha)=0}(f(\alpha)-T),
\]
where the roots of the derivative are repeated with multiplicity.
The fiber counts give the stated factorizations.
\end{proof}

\begin{proposition}\label{fields}
For a Morse polynomial $f$ over $k$ and a critical point $\alpha$,
$k(\alpha)=k(f(\alpha))$. The polynomials $f'$ and $D_f$ have the
same splitting field and the same multiset of irreducible factor
degrees. For even good $P$ a noncentral critical point $\alpha$
satisfies $k(P(\alpha))=k((\alpha-1/2)^2)$.
For odd good $P$ the polynomial $D_P$ is a polynomial in $T^2$
up to scalar.
\end{proposition}
\begin{proof}
Evaluation is a Galois-equivariant bijection between the critical
points and the critical values of a Morse polynomial. Stabilizers
are identical, which gives the field and orbit statements. Apply this
to $Q$ for the even assertion. In odd degree reflection pairs the
critical points with opposite values. There is no critical point at
the midpoint since the centered derivative is even with simple zeros.
The opposite values are distinct, hence nonzero. Pair the factors of
the discriminant.
\end{proof}

\begin{theorem}\label{mono}
The geometric and arithmetic Galois groups of $P(X)-T$ in their
natural actions are $S_n$ for odd good $P$ and
$C_2\wr S_d=(C_2)^d\rtimes S_d$ for even good $P$ of degree $2d$.
The corresponding groups of $Q(Z)-T$ are $S_d$.
Odd good polynomials and the half-degree polynomials of degree at least
two are indecomposable over the algebraic closure. Every nontrivial
decomposition of even good $P$ has right component affine-equivalent
to $(X-1/2)^2$.
\end{theorem}
\begin{proof}
One can compute geometric monodromy over $\C$ by embedding the
finitely generated coefficient field into $\C$ and extending algebraically
closed constants. For clarity, over an algebraically closed base the
splitting field is a regular function field. Its smooth connected
curve is geometrically integral and remains so after extending constants,
so neither the degree nor the permutation action changes.
The covering of the complement of the branch locus is connected
because the source is a projective line with finitely many points
removed. Thus the action is transitive. Finite branch loops generate:
a loop about infinity is the inverse of their ordered product.
For a Morse polynomial each finite branch loop is a transposition.
The graph with sheets as vertices and these transpositions as edges
is connected by transitivity. Transpositions on a connected graph
generate the full symmetric group. This proves the claims for odd
$P$ and for $Q$, including the trivial degree-one case.

In even degree the fibers of the inner square define blocks of size
two. The induced action on blocks is $S_d$ since restriction to
the splitting field of $Q(Z)-T$ is onto. The loop at $Q(0)$ fixes
all blocks and transposes the two sheets in one block. Conjugation
gives every independent block flip, hence the full wreath product.
Arithmetic monodromy contains geometric monodromy and preserves the
same block system defined over $k$. This gives equality in all cases.

Any decomposition with both degrees greater than one partitions the
generic fiber into equal-size blocks according to the inner values.
The full symmetric action has no such nontrivial partition.
In the wreath action, a block meeting two natural pairs contains both
pairs entirely: a flip in one pair fixes a point in the other, hence
preserves the block. This applies to each pair it meets. Primitivity
on pairs then forces the whole set. A proper nonsingleton block must
therefore be a natural pair. The right component has degree two and
takes the same value at $X$ and $1-X$ on the generic fiber. Since a
generic root is transcendental over the constants, this is a polynomial
identity. The right component is an affine function of $(X-1/2)^2$.
\end{proof}

\paragraph{A conditional strengthening for odd degrees.}
For odd good $P$ of degree $2d+1$, assume in addition that the
\emph{specialized} Galois group of $P'$ over $k$ contains the
independent flips of all $d$ reflection pairs. Then if one value
$v_i$ is selected from each opposite pair, the resulting $d$ elements
are linearly independent over $k$. Indeed, apply an individual flip to
$\sum a_iv_i=0$ and subtract to obtain $2a_iv_i=0$. All $v_i$ are
nonzero by Proposition~\ref{fields}. In particular equal sums of two
critical values come only from equal multisets or from two opposite
pairs summing to zero. This is the symmetric Sidon condition of
Kowalski and Soundararajan \cite{KS}. Theorem~\ref{mono} concerns the
transcendental parameter $T$ and supplies no such specialization
hypothesis.

\section{Difference curves and uniqueness}
For a polynomial $f$ put $R_f(U,V)=(f(U)-f(V))/(U-V)$.
For even good $P$ of degree $2d\ge4$, put
$W(X,Y)=R_Q((X-1/2)^2,(Y-1/2)^2)$. Then
\[
 P(X)-P(Y)=(X-Y)(X+Y-1)W(X,Y).
\]
\begin{theorem}\label{curves}
For Morse $f$ of degree $l\ge2$, the projective plane closure of
$R_f=0$ is smooth and geometrically irreducible of genus
$(l-2)(l-3)/2$. For $W=0$ the corresponding genus is
$(2d-3)(d-2)$, again with smooth geometrically irreducible closure.
\end{theorem}
\begin{proof}
At an off-diagonal zero the partial derivatives of $R_f$ are
$f'(U)/(U-V)$ and $-f'(V)/(U-V)$, which cannot both vanish.
On the diagonal $R_f(z,z)=f'(z)$ and at a zero both partial derivatives
equal $f''(z)/2\ne0$ by Taylor expansion.

For $W$ write $x=X-1/2$, $y=Y-1/2$. Where $xy\ne0$ the map to
$(x^2,y^2)$ has invertible differential. The origin is excluded by
$Q'(0)\ne0$. If $x=0$ and $y\ne0$, then $Q(y^2)=Q(0)$ and
$Q'(y^2)\ne0$ by regularity. Thus the partial derivative in $y$
does not vanish. Interchanging coordinates handles the other axis.

Up to scalar the leading forms are $(U^l-V^l)/(U-V)$ and
$(X^{2d}-Y^{2d})/(X^2-Y^2)$. Their roots on the line at infinity
are simple by the roots of unity description. This proves smoothness
at infinity too. A repeated component is singular along that component,
and distinct plane components intersect by B\'ezout, giving a singular
point. Thus both closures are geometrically irreducible. Apply the
smooth plane genus formula to degrees $l-1$ and $2d-2$ \cite{H}.
\end{proof}

\begin{corollary}
Over each fixed number field there are only finitely many solutions of
$f(x)=f(y)$ with $x\ne y$ for Morse $f$ of degree at least five defined
over that field. For even good $P$ of degree at least eight the analogous
statement holds outside $x=y$ and $x+y=1$. For nonconstant meromorphic
functions on $\C$ over complex coefficients, equality of the compositions
forces an identity on one of these lines in the respective ranges.
\end{corollary}
\begin{proof}
The indicated genera exceed one, so Faltings' theorem \cite{F}
gives finiteness. Meromorphic functions form a field. If neither
applicable linear factor is identically zero, one gets a nonconstant
map to the residual projective curve. At poles the homogeneous
coordinates extend by multiplying by a local parameter to the largest
pole order. By uniformization the map lifts from the simply connected
plane to the unit disk. Liouville's theorem makes the lift constant,
a contradiction. For the general uniqueness problem see \cite{Fu}.
\end{proof}

\section{Arithmetic applications}
\subsection{Equations in separated variables}
Let $k$ be a number field, $S$ a finite set of places containing the
Archimedean places and $\mathcal O_S$ its ring of $S$-integers. A fixed
bounded denominator means that $dx,dy\in\mathcal O_S$ for a fixed
$0\ne d\in\mathcal O_S$.

\begin{corollary}
Let $f$ have degree at least three and be either an odd good branch polynomial or the half-degree polynomial of an even good branch polynomial. Suppose $g\in k[X]$
has degree at least three, at least two distinct critical points and
distinct values at distinct critical points. Take $f$ defined over $k$.
There are infinitely many solutions of $f(x)=g(y)$ in $k^2$ with some
fixed bounded denominator if and only if
$f(X)=g(uX+v)$ for $u\in k^\times$, $v\in k$.
\end{corollary}
\begin{proof}
Theorem~\ref{fibers} gives the critical-point hypotheses for $f$.
Apply \cite[Theorem 1.1]{KT}. In the reverse direction take
$x\in\mathcal O_S$ and clear the denominators of $u,v$ once.
\end{proof}

For full branch polynomials of different degrees there is a more
specific conclusion. Here the normalization of the output is important.
We first record the needed valuations. Use one common embedding into
$\overline{\Q}_2$ under which the two kernels satisfy the assumptions
of Section 1. This holds in particular for kernels with rational moments
in $\Z_2$.

\begin{lemma}\label{valuations}
For an odd degree $m\ge3$, each normalized branch polynomial has a
critical value of negative valuation. For the minus polynomial of
degree $2m$ all noncentral critical values are units. For the plus
polynomial of degree $2m$, every noncentral critical point $\alpha$
is integral, and
\[
 \overline{2\PP_{2m}^+(\alpha)}
     =u(1+t),\qquad
 t=b(b+1),\quad b=\bar\alpha,\quad u=b^{2m-3}=(b+1)^{2m-3}
\]
when $b\ne0,1$. At $b=0,1$ the residue on the left is one.
\end{lemma}
\begin{proof}
For odd plus, Section 8 gives a critical value of $F_m$ of valuation
$-w$ with $m-1=2^aw$, hence $-w-1$ after normalization.
For odd minus, use the critical lift of zero from Section 2 with
$r=m+1$. Its $F_r$-value is a unit and division by $r$ gives negative
valuation. For even minus of degree $2m$ the index is $2m+1$ and
$v(2m)=1$. Section 13 gives just one nonintegral point, the midpoint.
All remaining values have nonzero residue $U_0$ by Section 11, and
the normalization divides by an odd integer. The assertions for
even plus follow from Section 2 with $r=2m$.
\end{proof}

\begin{theorem}\label{different}
Let $3\le m<n$ and let $f,g\in k[X]$ be the normalized full branch
polynomials of degrees $m,n$ respectively, from any two kernels and
signs guaranteed in Theorem~\ref{main}, with the common dyadic
realization above. For every fixed bounded denominator the equation
$f(x)=g(y)$ has only finitely many solutions in $k^2$.
\end{theorem}
\begin{proof}
By Theorem~\ref{fibers} each polynomial has simple critical points,
and no value occurs at more than two of them. The second assertion
of \cite[Theorem 4.2]{KT} gives finiteness except possibly for a
quadratic composition or simultaneous Dickson forms. We exclude both.

\paragraph{Quadratic composition.}
Suppose $f$ is indecomposable and $g=f\circ\nu$ with $\deg\nu=2$.
Then $n=2m$ and $m$ is odd by the reflection decomposition.
By Theorem~\ref{mono}, writing $Z=(X-1/2)^2$ gives
$g(X)=Q(Z)$ with $Q(Z)=f(uZ+v)$, $u\ne0$.
Every critical value of $f$ occurs at a noncentral critical point
of $g$ because $Q'(0)\ne0$. For $g$ in minus this contradicts
Lemma~\ref{valuations}.

For $g$ in plus, let $\mu=L((1-2Y)^2)/2=1-4m_1\in\Z_2$
for its kernel. The centered generating function gives
\[
 Q(Z)=Z^m+B Z^{m-1}+\cdots,\qquad
 B=\binom{2m}2(\mu+1/4).
\]
As $f(1-X)=-f(X)$, the polynomial $Q$ is odd about some point $z_0$.
Eliminating the coefficient of degree $m-1$ gives the unique such
center $z_0=-B/m$. Thus the reflection $Z\mapsto2z_0-Z$ preserves
the critical set of $Q$ and negates its values. In the variable
$T=Z-1/4=X(X-1)$ this map becomes
\[
 T\longmapsto -T-m-2(2m-1)\mu .
\]
It therefore interchanges residues zero and one since $m$ is odd.
Choose a critical lift of $b=0$ from Section 2 for $g$. It gives a
critical point of $Q$ with $T$ of residue zero and $2Q$-value of
residue one. Its image under the indicated reflection has $T$ of
residue one. Lifting back by $X(X-1)=T$ gives an integral noncentral
critical point of $g$ (the equation is monic and $Q'(0)\ne0$).
Now $b(b+1)=1$, so Lemma~\ref{valuations} gives residue zero for
$2Q$ there. Opposite values cannot have these different residues.
This excludes quadratic composition.

\paragraph{Dickson pairs.}
The alternatives in \cite[(4.6)]{KT} have degrees $(3,4),(3,5)$
or $(4,5)$, with inner polynomials $D_m(X,c^n),D_n(X,c^m)$ for
$c\ne0$, separate invertible affine changes of input and a common
invertible affine change of output. Here $D_j(X,b)$ denotes the
Dickson polynomial, distinguished from our earlier $D_j$ by its
second argument. Its identity
$D_j(u+b/u,b)=u^j+(b/u)^j$ gives critical values
$\pm2b^{j/2}$ for $j=3,4,5$. Indeed at
$u=\sqrt b\,\exp(\pi\mathrm i l/j)$ for $1\le l<j$ the right side
has derivative zero, the inner argument has nonzero derivative, and
the $j-1$ inner arguments are distinct. Both signs occur.
More explicitly, before the common affine change of output the two
critical values $V$ of either member of the pair satisfy
\[
 V^2=4(c^n)^m=4(c^m)^n=4c^{mn}.
\]
Both roots occur since $c\ne0$. This description is independent of
the choice of square roots in the Dickson parametrization.
The critical-value sets in each pair therefore coincide and have
size two. Degree five is Morse here and gives four values.
For $(3,4)$ write $x=X-1/2$. The centered cubic is $x^3+3Cx$,
where $C=\mu+1/4$ or $\mu+1/12$, hence $v(C)=-2$.
Its critical values $\pm2C\sqrt{-C}$ have valuation $-2$.
The quartic has midpoint value
\[
 L((1-2Y)^4)/2+6\mu c_2+c_4,\quad
 (c_2,c_4)=(1/4,1/16)\ \text{or}\ (1/12,1/80)
\]
using the quartic kernel's own integral $\mu$. The last term has
valuation $-4$ and is uniquely minimal. Thus these critical-value
sets differ. This completes the proof.
\end{proof}

\begin{corollary}
Take the normalized sums of Corollary~\ref{sums}, allowing the two
lengths to differ and each sign to be chosen within its stated range.
Equality of two such polynomials evaluated at integers has only finitely
many solutions for distinct degrees at least three. The same holds for
$S$-integral arguments in a fixed number field.
\end{corollary}
\begin{proof}
Their moments are rational and dyadically integral. Apply
Theorem~\ref{different} with denominator one. Multiplying only one
side by a degree-dependent constant is not part of the assertion.
\end{proof}

\subsection{Simultaneous irreducible translates and M\"obius sums}
\begin{corollary}
Let $f\in\Q[X]$ be a normalized odd good polynomial or the monic
half-degree polynomial of an even good polynomial, of degree $l\ge2$.
For every sufficiently large prime $p$ and distinct
$h_1,\ldots,h_s\in\FF_p$, $s\ge1$, one has
\[
 \#\{t\in\FF_p:\ f(X)+t+h_i\text{ is irreducible for all }i\}
 =p/l^s+O_{l,s}(\sqrt p),
\qquad
\]
\[
 \sum_{t\in\FF_p}\prod_{i=1}^{s}\mu_p(f(X)+t+h_i)
 =O_{l,s}(\sqrt p),
\]
where $\mu_p$ is zero on nonsquarefree polynomials and $(-1)^j$
on products of $j$ distinct monic irreducibles.
\end{corollary}
\begin{proof}
Exclude denominator primes, primes dividing the degree and primes of
bad reduction for $f'$ or the critical-value discriminant $D_f$.
The separability conditions in Theorem~\ref{fibers} exclude only
finitely many primes. The reduced polynomial is Morse. Apply
\cite[Theorems 1 and 2]{KR} directly to the two displayed estimates.
The second estimate also follows from the general class-function
statement in \cite[Theorem 3]{KR}. For the second assertion, on squarefree
polynomials the function is $(-1)^l$ times the sign of the Frobenius
permutation. Its mean on $S_l$ is zero. At most $s(l-1)$ choices of
$t$ give a nonsquarefree translate in the list, so these terms do not
affect the bound. The degree and $s$ are fixed in these estimates.
\end{proof}

\section{Reproducibility and use of tools}\label{compute}
The supplementary directory \texttt{anc/} contains the scripts, logs
and parameter file. Execute the commands from inside that directory.
Use Python 3.12 with assertions enabled, without the \texttt{-O} option.
Run \texttt{python Check-Classification.py} and
\texttt{python Check-F16.py} from the enclosed directory with assertions
enabled. The first command includes the converse computation. The
forward proof uses only the elimination, field enumeration and precision
four tests. The logs record runs with SymPy 1.14.0 and python-flint 0.9.0.
The separate JSON file contains the converse parameters.

As a supplementary test, \texttt{Check-Uniform.py} compares 256 pairs
of evaluations in the four residue settings, including $v(r)=20$.
It changes $r$ by $16(Q-1)$ and varies the moments within one cell,
using nonzero higher moments for one member of each pair.
It also checks the formula for the additional invariant against the
directly evaluated numerator. The tests are independent of the logical
use of the finite sieve.

\paragraph{Second implementation.}
The standalone Python program \texttt{audit.py} computes the eight
Sylvester determinants, factors them by trial division over the binary
field and enumerates all candidate pairs without orbit reduction.
It uses field moduli 31, 117 and 2047 for degrees four, six and ten.
For each pair the two equalities for the powers are ordered, as justified
in Section 2. It evaluates the original polynomial by Horner's rule,
taking higher moments $m_i=(-5)^i$ for $i\ge3$. At modulus $2^h$
one may discard every index $j>h$ by $v(k_j)\ge j-1$.
Starting with a binary lift, Newton steps from precision $k$ to $k^2$
for $k=2,4$ use the full derivative. A unit raised to
$(Q-1)k/2$ is one modulo $k$, so modular inversion by exponentiation
suffices. The output from 3328 critical value evaluations gives the
same table. This count includes both points in the zero tests.
The separate \texttt{stress.py} tests the invariant and periodicity on
896 pairs with valuations up to 100. Both programs use the Python
standard library only. The finite exhaustive calculation and the
supplementary tests have different roles.
\paragraph{Independent check.}
Run \texttt{python Appell-Independent-Check.py} with SymPy.
The program imports no other manuscript program. It recomputes
the eight resultants and works with the binary moduli
\[
 X^2+X+1,\quad X^4+X^3+1,\quad X^6+X^5+1,\quad X^{10}+X^3+1.
\]
For each $b\ne0,1$ it computes the order of $b/(b+1)$ and enumerates
all exponents congruent to three modulo that order. It groups the
residues by exponent and ordered pair of powers, then tests
\eqref{elim} on all nonreflected pairs without choosing orbit
representatives. The four fields give respectively $0,0,18,10$
candidate records including the sign and digit conditions.
The zero-value test in the first field is separate.

The program evaluates $R_r$ directly modulo 16 using the divided
expansion of Section 4. Raising a unit lift to $Q^4$ gives its
Teichm\"uller representative modulo 16, since this exponent fixes
the representative and kills the principal unit modulo 16.
The inverse of three is eleven modulo 16. The resulting
$28\cdot4\cdot16=1792$ pair comparisons and $8\cdot32=256$
zero tests give the same excluded sets. These counts refer to
comparisons, whereas the preceding count of 3328 refers to
individual evaluations by a different program. The transcript
is \texttt{Independent.log}. In the code, \texttt{P} stands for
$\iota$ and \texttt{a} for $a_2$ in the even-index calculation.

\paragraph{Running the certificates.}
From \texttt{anc/}, run \texttt{python Verify.py} for a standard-library
route. It executes the exhaustive calculation in \texttt{audit.py},
reconstructs the witnesses by running \texttt{Appell-Converse.py}
with \texttt{--export} in a temporary directory, compares the resulting
records with \texttt{Appell-Parameters.json}, and runs
\texttt{Check-Witnesses.py}. The corresponding transcripts are
\texttt{audit.log}, \texttt{Exact.log} and \texttt{Witnesses.log}.
The labels $1,-1,0$ in the first log mean plus, minus with distinct
$t$, and the minus zero test respectively. To recompute the first
implementation as well, install SymPy and python-flint as above and run
\texttt{python Verify.py --all}. This additionally checks the transcripts
\texttt{Combined.log}, \texttt{F16.log}, \texttt{Uniform.log} and
\texttt{stress.log}, ignoring only an unordered summary line in
\texttt{Combined.log}. The final table is compared in full.
The same command runs the independent normalized check and compares
its output to \texttt{Independent.log}. The complete run is listed in \texttt{Verification.log}.
No random choices, network access or external databases are used
by the certificates.

\paragraph{Provenance.}
The author directed the research and proposed the underlying dyadic
approach. OpenAI's ChatGPT assisted extensively with the development
of the arguments, literature searches, computational experiments,
certificate programs, verification and preparation of the manuscript.
The implementations provide algorithmically distinct checks developed
with AI assistance. They do not constitute external peer review or a
proof formalized in a proof assistant.

\end{document}